\documentclass[11pt,a4paper,twoside]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern,microtype}
  \DisableLigatures[-]{family=lmtt}
\else
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\ifXeTeX
  \DeclareMathSizes{10.95}{10.95}{8}{7}
  \DeclareMathSizes{10}{10}{7}{5}
  \DeclareMathSizes{9}{9}{7}{5}
\fi
\usepackage{booktabs,array,enumitem,graphicx}
\usepackage[a4paper,hmargin=27mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{18324C}
\definecolor{tealblue}{HTML}{006355}
\definecolor{copper}{HTML}{99431C}
\newcommand{\PaperTitle}{Directed Girth Within One of the Caccetta–Häggkvist Bound}
\newcommand{\ShortTitle}{Directed Girth and the Caccetta--Häggkvist Bound}
\usepackage[breaklinks=true,bookmarksnumbered=true,bookmarksdepth=2,
 colorlinks=true,linkcolor=ink,urlcolor=tealblue,citecolor=tealblue,
 pdfauthor={Junru Li},pdftitle={\PaperTitle}]{hyperref}
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt,leftmargin=*}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\numberwithin{figure}{section}
\numberwithin{table}{section}

\newcommand{\E}{\mathbb E}
\newcommand{\out}{N^+}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\BB}{\mathcal B}
\newcommand{\OO}{\mathcal O}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{\LARGE\bfseries Directed Girth Within One of the\\[2pt]Caccetta--Häggkvist Bound}
\author{Junru Li\thanks{This work was primarily generated by GPT-6.3 Astra.
The author understands the research questions and the results but does not
understand the intermediate steps of the proofs.}}
\date{December 27, 2026}
\begin{document}
\maketitle
\begin{abstract}
We present a proposed computer-assisted proof that every nonempty finite
loopless simple digraph on \(N\) vertices with minimum outdegree at least
\(r\ge1\) has a directed cycle of length at most \(\lceil N/r\rceil+1\).
Equivalently, directed girth at least \(g\) forces \(N\ge(g-2)r+1\).
The Caccetta--Häggkvist conjecture asks for \(\lceil N/r\rceil\).
We compare the sizes of two out-balls whose radii sum to \(g-1\).
A thin layer forces paths back into the preceding ball. Each such path
rules out arcs at several distances. Averaging over the starting vertex
then relates slow growth at one vertex to faster growth at vertices it
can reach. Finite interval estimates cover \(7\le g\le499\) uniformly
in \(r\). An analytic induction covers all \(g\ge500\).

\end{abstract}
\section{Introduction}\label{intro}
How short a cycle does a minimum outdegree condition force?
If each vertex offers \(r\) choices, the conjecture of Caccetta and
Häggkvist \cite{CH} predicts a cycle within \(\lceil N/r\rceil\) steps
in every \(N\)-vertex digraph. We study the next integer.

\begin{theorem}[Computer-assisted bound]\label{main}
Let \(D\) be a finite nonempty loopless simple digraph on \(N\) vertices,
with minimum outdegree at least an integer \(r\ge1\). Its directed girth satisfies
\[
                    g(D)\le \ceil{N/r}+1.
\]
Equivalently, for every integer \(g\ge2\), absence of a directed cycle of
length less than \(g\) implies \(N\ge (g-2)r+1\).
\end{theorem}

Here opposite arcs are allowed and form a cycle of length two. A positive
minimum outdegree guarantees a cycle. Taking \(g=g(D)\), the equivalence
is the elementary identity \(g-2<N/r\) if and only if \(g-1\le\ceil{N/r}\).
The strict inequality matters when \(r\) divides \(N\).

For comparison, on \(\mathbb Z/N\mathbb Z\) join each vertex to its next \(r\)
successors, where \(1\le r<N\). The sum of the positive steps on a cycle
is at least \(N\). Conversely one can write \(N\) as the sum of
\(\ceil{N/r}\) terms in \(\{1,\ldots,r\}\), taking steps of size \(r\)
until the last step. The partial sums give a cycle. This example attains
the conjectured bound. At \(N=3r\), for instance, our assertion still
allows girth four. It leaves the directed triangle question open.

\subsection{Earlier Results and the Rounding Issue}
The exact bound is known for \(r=2\) by Caccetta and Häggkvist \cite{CH},
for \(r=3\) by Hamidoune \cite{Ham}, and for \(r=4,5\) by Hoàng and
Reed \cite{HR}. Shen \cite{Sh00} proved the bound
\(\max\{\lceil N/r\rceil,2r-2\}\), giving the conjecture for
\(N\ge2r^2-3r+1\). These results illustrate why a uniform estimate has to
address degrees growing with the order. Sullivan \cite{Sul} surveys the
early literature and related problems.

The additive approach asks for a constant independent of both parameters.
Chvátal and Szemerédi \cite{CS} obtained \(N/r+2500\) by a reduction to
smaller digraphs. Nishimura \cite{Nis} reduced the constant to \(304\)
and Shen \cite{Sh02} to \(73\). A complementary result of Aharoni,
Berger, Chudnovsky, Guo and Zerbib \cite[Theorem 1.2]{AB} controls girth
by the sum of reciprocal outdegrees. Its ability to distinguish the last
layer of a ball from its interior is important here.

Two recent preprints are particularly close to this work.
Liu \cite[Theorem 1.1]{L} obtains \(\lfloor N/r\rfloor+4\) by comparing arcs present and
missing between successive layers and certifying lower bounds for balls.
Arendacz, Grzesik, Kuc and Sikora (AGKS) \cite[Theorem 1.1]{AGKS} obtain
\(N/r+5/2\), in a weighted form. They use auxiliary digraphs built from
short walks, and, for smaller girths, combine cuts with Liu's method and
bounds on coverage by paths. We use the versions specified in the references.
In particular, we distinguish their numerical conclusions from the local
lemmas used in the finite computations below.

Write \(N/r=k+\theta\) with \(k\) integral and \(0\le\theta<1\).
The comparison with AGKS is clearest after taking integer parts.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Range of \(\theta\) & AGKS & Theorem~\ref{main} & Conjecture\\
\midrule
\(0\)                 & \(k+2\) & \(k+1\) & \(k\)\\
\(0<\theta<1/2\)      & \(k+2\) & \(k+2\) & \(k+1\)\\
\(1/2\le\theta<1\)    & \(k+3\) & \(k+2\) & \(k+1\)\\
\bottomrule
\end{tabular}
\end{center}
The column for Theorem~\ref{main} improves the rounded conclusion of AGKS by one when
\(\theta=0\) or \(\theta\ge1/2\). For example, when \(N=7r\), it gives
eight in place of nine. For \(0<\theta<1\), the stronger real inequality
\(g(D)\le N/r+1\) would already give the conjectured integer bound.

A related result for a restricted class is worth distinguishing.
Ai, Gutin, Hao and Liu \cite[Theorems 1.3 and 1.5]{AGHL} obtain
\(N\ge g(D)r\) for bipartite digraphs. Their proof compares layers of
opposite parity and restricts the endpoints of a pair count.
We also restrict endpoints, but weight several sets simultaneously
and use a change of root that requires no bipartition.
The weighted reduction and pair count have direct counterparts in
\cite[Lemmas 2.2 and 2.3]{AGHL}.

\subsection{The Argument in Outline}
Normalize the outgoing mass of each vertex to one. Starting at \(x\),
write \(b_i(x)\) for the mass reached in one to \(i\) steps. If \(m+n=g-1\),
a path of length at most \(m\) from \(x\) to \(y\) rules out a return of
length at most \(n\). Counting both orientations gives a strict upper
bound on the mean of \(P(x)=b_m(x)+b_n(x)\). In the cyclic example,
until wraparound, \(b_i=i\) and \(P=g-1\). To contradict the existence of
a small graph we can afford to lose just one unit from this value.

Here is the obstacle. A lower bound on each new layer loses a little at
each step. Even when these estimates are close to sharp individually, their
sum can lose more than one. We retain information about \emph{where}
the loss takes place. If a new layer has mass \(1-\delta\), each vertex
of the preceding ball sends mass at least \(\delta\) back into that ball.
These internal arcs have two effects.
\begin{enumerate}
\item A return path makes a whole family of potential outgoing arcs
impossible. We count their effect at several distances with the correct
multiplicity. The resulting lower bound on internal reachability competes
with an upper bound from counting pairs.
\item A vertex on the boundary can itself serve as a new root. Growth
inside and outside the old ball contributes to its two balls in disjoint
sets. Summing the gains over such roots forces better growth at the
original root.
\end{enumerate}
Lemma~\ref{unified} puts these effects into a single inequality.
It guarantees a root at which the total gain among reachable vertices
is small compared with the loss at the root. Our aim in each range is
to prove the reverse inequality at every root. Only the lower estimates
and the weights change.

We give the return argument in Sections~\ref{sec:returns}--\ref{sec:pressure}.
Sections~\ref{sec:cut}--\ref{sec:joint} develop the second-root argument,
including the extra estimates needed in the intermediate range.
Section~\ref{sec:infinite} replaces the finite comparisons by explicit
inequalities for large \(g\). Section~\ref{sec:verification} collects
the coverage and the reproducibility details. Table~\ref{tab:guide}
gives the ranges in numerical order.

\paragraph{Where the computation enters.}
No list of digraphs is enumerated. At each fixed girth we derive necessary
inequalities for real masses. A finite certificate then rules out all
masses satisfying them. In particular, the calculations for
\(g=26,\ldots,32,34\) have two distinct parts. Local estimates give
tables of lower bounds, and a weighted comparison uses these tables to
exclude a counterexample. Repeating the second calculation alone does
not verify its inputs. Section~\ref{sec:verification} describes both
parts and identifies the separate verification archive.
\begin{table}[htbp]
\centering\small
\caption{How we apply Lemma~\ref{unified} after the elementary cases. For the large-girth argument one may read
Sections~\ref{sec:setup}, \ref{sec:cut}, \ref{sec:two} and
\ref{sec:infinite} consecutively.}
\label{tab:guide}
\begin{tabular}{@{}llr@{}}
\toprule
Girth & Last step in the contradiction & Section\\
\midrule
\(2\)--\(6\) & Ordinary growth & \ref{sec:setup}\\
\(7\)--\(14\) & Counting internal pairs and returns & \ref{sec:returns}\\
\(15\)--\(25\) & Iteration at a selected root & \ref{sec:pressure}\\
\(26\)--\(32\), \(34\) & Weighted counts across sets of roots & \ref{sec:joint}\\
\(33\), \(35\)--\(40\), \(42\) & Conditional growth and a common line & \ref{sec:refine}\\
\(41\), \(43\)--\(92\) & A smaller exceptional set & \ref{sec:middle}\\
\(93\)--\(499\) & Two-root averaging & \ref{finite93}\\
\(500\) and above & Analytic induction & \ref{sec:infinite}\\
\bottomrule
\end{tabular}
\end{table}
\subsection{A Guide to the Notation}
We use one scale for both vertices and sets. In the original graph
a unit of mass is \(r\) vertices. At a weighted vertex it is the total
mass of its out-neighbours. The radii \(m,n\) divide \(g-1\) as
evenly as possible. The table lists the quantities used to compare
different roots. Other letters in local counting arguments are defined
where they occur.
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.235\linewidth}p{.69\linewidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
\(M=g-2,\ T_0\) & Target order in units of mass, and actual total mass\\
\(K\) & Order bound available in the current growth calculation\\
\(F_i(x),\ b_i(x)\) & Positive out-ball through distance \(i\), and its mass\\
\(\Lambda_i(x),\ \lambda_i(x)\) & Vertices first reached at step \(i\), and their mass\\
\(B_i,\ \beta_i\) & Lower bound valid at every root, and one at a specified root\\
\(P(x),\ u(x)\) & Sum \(b_m(x)+b_n(x)\), and signed excess \(P(x)-M\)\\
\midrule
\(L(x)=1-u(x)\) & Loss relative to the cyclic example\\
\(B_*,\ U=g-1-B_*\) & A lower bound for \(P(x)\), and the resulting upper bound on loss\\
\(S(x)=U-L(x)\) & Gain \(P(x)-B_*\) over the local lower bound\\
\(P,\ Q\) & Prefix length and an upper bound on the mass reaching an endpoint
within that many steps\\
\(Y(x)\) & Integral of \(S\) over the prefix at \(x\)\\
\bottomrule
\end{tabular}
\end{center}
For example, at \(g=26\) the two radii are \(12,13\) and the mass
threshold is \(24\). The local calculation gives \(B_*=23.7600278\).
A root with \(P(x)=24\) would therefore have \(L(x)=1\) and
\(S(x)=.2399722\). A smaller value of \(P(x)\) increases the loss and
decreases the gain by the same amount. The key question is how much
gain such a root forces at the vertices it reaches.
\section{Weights, Pairs and Growth}\label{sec:setup}
We will frequently use the fact that a positive closed walk contains
a cycle of no greater length. All distances are directed. Give the vertices
positive masses \(\mu(v)\), put \(T_0=\mu(V)\), and write
\(\int f\,\dd\mu=\sum_v\mu(v)f(v)\) and \(\E f=T_0^{-1}\int f\,\dd\mu\).
The outgoing mass of \(v\) is \(\mu(\out(v))\). Splitting a vertex into
independent copies of the same total mass, retaining all arcs between
copies of adjacent vertices, preserves the girth lower bound by projection.

Call \(k\) an \emph{order bound} at \(h\) if every positive weighting
of a digraph of girth at least \(h\) and minimum outgoing mass \(a>0\)
has total mass at least \(ka\). An unweighted order bound extends to
rational masses by splitting into equal copies, and to real masses by
continuity. In particular, a nonempty set of mass \(b\) has a vertex
sending at most \(b/k\) into the set. The same splitting argument applied
to \cite[Theorem 1.2]{AB} gives, whenever all denominators are positive,
\begin{equation}\label{harm}
       \frac{h}{2}\le\sum_v\frac{\mu(v)}{\mu(\out(v))}.
\end{equation}
This also applies to any induced subgraph with positive outgoing masses.

\subsection{The Minimal Support Reduction}
Fix \(g\ge4\) and put
\[
  K=g-2,\qquad c=1-1/K,\qquad
  m=\floor{(g-1)/2},\qquad n=\floor{g/2}.
\]
In particular \(m+n=g-1\). Sums over \(j=m,n\) always have two terms,
including when \(m=n\). For example, \(P(x)=2b_m(x)\) at odd girth. Suppose that \(N\le Kr\). Mass \(1/r\) at each
vertex gives a graph of total mass at most \(K\) and minimum outgoing
mass at least one.

\begin{lemma}\label{minimal}
We may choose such a weighted counterexample with all outgoing masses
one. On every nonempty proper subset, for every positive reweighting, some vertex
sends at most a fraction \(1/K\) of the subset mass into the subset.
\end{lemma}
\begin{proof}
Minimize the number of vertices among all such weighted examples.
A violation on a proper subset would give a smaller example after scaling
its mass to \(K\). On the chosen digraph minimize total mass subject to
nonnegative coordinates and all outgoing masses at least one. The
optimal face is nonempty and bounded. At an extreme point every coordinate
is positive, since otherwise we could drop the zero coordinates.
There must therefore be as many independent tight outgoing constraints
as vertices. All outgoing constraints are tight.
\end{proof}
We call the second assertion the \emph{subset property}. Deleting arcs preserves it. When a
vertex is split into copies, we use it on sets whose projection omits
at least one original vertex. Indeed, add the masses of the copies over
each original vertex and apply the property to the projected set.
Any surviving copy of the vertex so obtained has at most the same
outgoing mass in the selected set. The same bound with \(K\) holds
on every digraph of girth at least \(g\) with fewer vertices than the
chosen graph, by minimality. We will sometimes use an ordinary
order bound instead, in which case no minimality is needed.

\subsection{The Pair Inequality}
The two-ball count of Liu \cite[Lemma 2.1]{L} and
AGKS \cite[Lemma 6.8]{AGKS} will be our starting point.
Write \(F_i(x)=\BB_i(x)\) for the vertices reached from \(x\) in one
through \(i\) steps, with \(F_0=\varnothing\). Put
\(b_i=\mu(F_i)\), \(\Lambda_i=F_i\setminus F_{i-1}\),
\(\lambda_i=\mu(\Lambda_i)\), suppressing \(x\) where convenient.
For \(i<g\) the root is absent. Set \(P=b_m+b_n\).
For an ordered pair \((x,y)\), the events \(y\in F_m(x)\) and
\(x\in F_n(y)\) are disjoint, and both fail on the diagonal. Thus
\begin{equation}\label{pair}
 \int P\,\dd\mu\le T_0^2-\sum_v\mu(v)^2<K T_0 .
\end{equation}
The first inequality applies on any vertex set using paths confined to
that set, and also if only the endpoints are restricted. More generally,
the positive in-ball of radius \(p\) at \(y\) has mass at most
\(T_0-b_{g-1-p}(y)\). We will use this observation to change the order
of summation over two roots.

\subsection{One Averaging Principle for All Girths}\label{sec:average}
Write \(M=g-2\) for the mass threshold (currently \(K=M\)) and let
\[
                    u(x)=P(x)-M .
\]
Thus \(\E u<0\) in a counterexample. Write \(z_+=\max(z,0)\). We give the principle that will
rule this out throughout the paper. Its basic form compares an integral
over the vertices reached from \(x\) with the contribution of \(x\)
as a possible endpoint. The additional terms measure paths entering
a specified subset.

\begin{lemma}[Change of root]\label{unified}
Let \(0\le p_0\le m\) be an integer. Suppose \(I(y)\) bounds from
above the mass of roots reaching \(y\) in one through \(p_0\) steps.
Let \(\Phi\ge0\) be
any function on the possible values of \(u\). For a set \(R\) and a real
number \(z\) write
\[
 A_R(x)=\ind_{x\notin R}\mu(F_{p_0}(x)\cap R),\qquad
 C_{R,z}(x)=\frac{Mz^2+\ind_{x\in R}\{M(1-2z)-u(x)\}}{2}.
\]
For any finite list of such pairs with weights \(\kappa_{R,z}\ge0\)
and any constant \(\rho>0\), some root \(x\) satisfies
\begin{equation}\label{oneprinciple}
 \int_{F_{p_0}(x)}\Phi(u(y))\,\dd\mu(y)
  +\sum_{R,z}\kappa_{R,z}\big(A_R(x)-C_{R,z}(x)\big)
  < I(x)\Phi(u(x))-\rho u(x).
\end{equation}
The list may be empty.
\end{lemma}
\begin{proof}
By summing over the endpoints first, the expectation of the integral
is at most \(\E[I\Phi(u)]\). Put \(f=\mu(R)/T_0\). Within \(R\)
the two orientations of each unordered pair together contribute at
most twice to the two balls. Across its boundary, a path of length
at most \(p_0\) into \(R\) precludes both reverse contributions.
There are at most \(\mu(R)^2\) units of internal contribution
and \(2\mu(R)(T_0-\mu(R))\) across the boundary. Dividing by \(T_0\)
gives
\[
  2\E A_R+\E[\ind_R P]\le T_0 f(2-f)
       \le M(2f-2fz+z^2).
\]
The last inequality uses \((f-z)^2\ge0\). Substituting \(P=M+u\)
gives \(\E A_R\le\E C_{R,z}\). The mean of the right side of
\eqref{oneprinciple} is strictly larger since \(\E u<0\).
\end{proof}

\paragraph{How the Choices Fit Together.}
The following specializations explain the order of the proof.
\begin{enumerate}
\item For \(\Phi=0\) with no crossing terms we need only rule out
\(u(x)<0\) by local estimates. This suffices for \(4\le g\le14\).
\item For \(\Phi(u)=u_+\) with \(I=\rho\) constant, the right side
is \(I(-u(x))_+\). The selected root must have a deficit, and the
total excess it sees is small. This gives the iteration through \(25\).
\item If \(P\ge B_*\), take \(\Phi(u)=u+M-B_*\) and write
\(L=1-u,\ U=g-1-B_*\). Then \(\Phi(u)=U-L\). With constant \(I\),
any lower bound for the integral of the form \(I(U-1)+w(L-1)\)
with \(w\ge0\) and \(I+w>0\) contradicts \eqref{oneprinciple}
with \(\rho=I+w\). This is the comparison used in the two-root
argument, including the analytic induction.
\item For the tightest finite comparisons, use a piecewise affine
function of \(U-L\) and take \(R\) to be upper level sets of \(U-L\).
This gives Lemma~\ref{joint} with \(\rho=1\).
\end{enumerate}
Thus all the subsequent estimates have the same purpose. They bound
from below what a root must see if its own two balls are too small.

\subsection{Local Bounds and a First Example}
A local lower bound at radius \(j<g\) requires outgoing mass at least one
only at the root and at vertices reached before step \(j\). Through radius \(j\) we require
the subset property on every nonempty subset of \(F_j\), including
\(F_j\) itself. This holds in the minimal example because the root is
absent. There is no
upper bound on the total mass of the local graph. A bound for both radii
requires these assumptions through the larger one. By scaling, a common
outgoing requirement \(u>0\) multiplies every such lower bound by \(u\).
We use \(B_i\) for unconditional local bounds, starting at \(B_0=0,B_1=1\).
A lower bound \(\beta_i\) valid only at the root in question may be
stronger. This distinction is essential when we change roots.

\begin{lemma}[Ordinary growth]\label{growth}
Suppose \(b_{i-1}\ge y,\ b_i\ge x\), where \(0\le y\le x\) and
\(1\le i\le g-2\). Assume the local hypotheses through radius \(i+1\).
With outgoing requirement \(u\ge0\), a lower bound for \(b_{i+1}\) is
\begin{equation}\label{ordinary}
 \OO(y,x;u)=\max\left\{x,\ cx+u,\ x+u-\frac{u(x-y)}{gu/2-y}\right\}.
\end{equation}
Use the fraction only for \(gu/2-y>u>0\). If \(0<u\le1\) and mass
at least \(z\) in \(F_{i-1}\) has outgoing mass at least one, one may
use the denominator \(s=gu/2-y+(1-u)z\) when \(s>u\).
\end{lemma}
\begin{proof}
Let \(Y=b_{i-1}\), \(X=b_i\), and \(d=u+X-b_{i+1}\). Every vertex of
\(F_i\) sends at least \(d\) into \(F_i\), so \(d\le X/K\) if the ball
is nonempty. If the ball is empty, the root alone suffices.
For \(d>0\), applying \eqref{harm} within \(F_i\) gives
\[
       g/2\le z+(Y-z)/u+(X-Y)/d .
\]
Here take \(z=0\) in the ordinary case. Since \(d\le u\), replacing
\(Y\) by \(y\) increases the right side weakly. Rearrangement yields
\(b_{i+1}\ge X+u-u(X-y)/s\), nondecreasing in \(X\) for \(s>u\).
If \(d\le0\) the assertion follows from \(b_{i+1}\ge X+u\).
\end{proof}

For later use define \(V_{i,k}(u)\) for \(k\ge1,\ 0\le u\le1\).
The first \(k\) steps have outgoing requirement one and subsequent steps
require \(u\). Start with \(0,1\). At step \(i+1\) the following bounds
are available. We take their maximum.
\begin{itemize}
\item \(B_{i+1}\) if \(i+1\le k\), and \(uB_{i+1}\) otherwise,
\item \eqref{ordinary} on the previous two entries at requirement \(u\),
\item the improved denominator for \(i\ge k\ge2\), with
\(z=V_{k-1,k}(u)\).
\end{itemize}
These assertions follow by induction, since all points at distance at most
\(k-1\) still have the larger requirement. For \(u=0\) retain the bounds
for the first \(k\) steps and monotonicity.

\begin{example}\label{small}
For \(g\le3\), \(N\ge r+1\) suffices. For \(g=4,5,6\) the rule
\(b_{i+1}\ge1+cb_i\) gives respectively
\(P\ge5/2,10/3,65/16\), each exceeding \(K\).
For instance at \(g=6\), \(b_2\ge7/4\) and \(b_3\ge37/16\).
This contradicts \eqref{pair}. At \(g=7\) the same rule gives only
\(2(1+4/5+16/25)=4.88\), short of the required five. We next remedy
this loss by tracking the endpoints of return paths.
\end{example}
\section{How a Return Affects Several Distances}\label{sec:returns}
Fix a root and an index \(1\le p\le n-1\). Write
\[
 H_0=F_{p-1},\quad W=F_p,\quad Z=\Lambda_p,\quad T=\Lambda_{p+1},
 \]
\[
 t=\mu(H_0),\quad x=\mu(W),\quad z=x-t,\quad y=b_{p+1}.
\]
Every vertex of \(H_0\) sends at least one into \(W\). Every vertex of
\(W\) sends at least \(\delta=1+x-y\) into \(W\), since it sends at
most \(y-x\) into the next layer. The two lower bounds on outgoing
mass use only the local hypotheses through radius \(p+1\). For \(v\in W\), let
\(J_i(v)\) be the mass reached in one through \(i\) steps within \(W\),
and put \(J=J_m+J_n\). We will bound \(\int_Z J\,\dd\mu\) from both sides.
Define
\[
 a_i=\sum_{\substack{j=m,n\\j>i}}c^{j-1-i},\qquad A=a_0,\quad
 D=\sum_{i=0}^{n-1}a_i,\qquad G_l=\sum_{i=0}^{l-1}c^i.
\]
In this and the next section \(D\) denotes a number.

\subsection{An Upper Bound from the Interior}
Suppose we have nondecreasing lower bounds \(\beta_i\le b_i\) with
\(\beta_0=0\). When \(p>1\) put \(u_0=0\), \(u_i=\beta_i\) for
\(1\le i\le p-2\), \(u_{p-1}=t\). Assign mass \(M'_i=u_i-u_{i-1}\)
to group \(i\) from the unassigned part of \(F_i\), in increasing
order. This is possible by the prefix bounds, with fractional assignment
if necessary. Starting at a point of group \(i\), the first \(k=p-1-i\)
steps stay in \(H_0\).

For a vertex of this group let \(a(v),z(v)\) be the masses of \(H_0,Z\)
reached within \(W\) by distance \(j\), for \(j=m\) or \(n\). Put
\(\ell=(1-z(v))_+\). On paths confined to \(H_0\) each vertex expanded
sends at least \(\ell\) into \(H_0\). Hence \(a(v)\ge\ell B_j\), and
\(a(v)\ge V_{j,k}(\ell)\) for \(k>0\). Choose numbers satisfying
\[
 \ell\le\rho_{i,j}a(v)-C_{i,j},\quad
 \rho_{i,m}\ge\rho_{i,n}>0,\qquad
 1\ge\gamma=s_1\ge s_2\ge\cdots,\quad s_i=\rho_{i,m}+\rho_{i,n}.
\]
Take \(C_{i,j}=0,\rho_{i,j}=1/B_j\) if \(k=0\). An explicit choice for
the other groups in the finite calculation is given in
Section~\ref{sec:verification}. The interior estimates below are used
only when such coefficients exist. Define
\begin{align}
 U(t)&=\sum_{i=1}^{p-1}M'_i
 \left[s_i\left(t-\frac{u_i+u_{i-1}}2\right)-C_{i,m}-C_{i,n}\right],
 \label{upperU}\\
 C(x,t)&=x^2-t^2-2t+U(t).\label{capC}
\end{align}
For \(p=1\) use \(t=U=\gamma=0\).

\begin{lemma}[Internal pairs]\label{spending}
With the preceding choices,
\begin{equation}\label{internal}
 (B_m+B_n)\delta_+ z\ \le\ \int_Z J\,\dd\mu\ \le\ C(x,t).
\end{equation}
The sum \(B_m+B_n\) may be replaced by a certified joint local bound.
\end{lemma}
\begin{proof}
The lower bound is local growth inside \(W\), after scaling.
For the upper bound, consider two points of \(H_0\) in groups \(i,l\),
\(i\le l\). Weight reachability at distance \(j\) from group \(i\) by
\(\rho_{i,j}\), and similarly for \(l\). If one direction is seen by
distance \(m\), the opposite direction is unavailable even at \(n\).
If both are seen only at \(n\), the weighted sum is at most
\((s_i+s_l)/2\). Either way the pair contributes at most \(s_i\).
Integrating over unordered pairs gives the term
\(M'_i s_i(t-(u_i+u_{i-1})/2)\) for pairs whose earlier group is \(i\),
allowing half the diagonal in the upper bound. Subtracting the intercepts
shows that the integral of the two values of \(\ell\) is at most \(U(t)\).
Hence the contribution from \(H_0\) to \(Z\) is at least \(2t-U(t)\).
The total contribution of pairs with at least one endpoint in \(Z\)
is at most \(x^2-t^2\) by the argument of \eqref{pair}. Subtraction proves
the claim.
\end{proof}

Keeping earlier groups fixed, the final group has zero intercept and
\(U'(t)=\sum_i M'_i s_i\le\gamma t\). We also need a variant for \(p\ge2\).
Move mass \(f\) from \(Z\) into the last interior group, requiring only
\(1-a\) outgoing mass into \(W\) from the enlarged interior, \(0\le a\le1\).
The guaranteed first \(k\) steps from earlier groups are unchanged.
Replacing \(\ell\) by \((1-a-z(v))_+\) in the proof bounds the integral
on the remaining part of \(Z\) by
\begin{equation}\label{enlarge}
 C(x,t+f)+2a(t+f)\le C(x,t)-[2+(2-\gamma)t]f+2a(t+f).
\end{equation}

\begin{example}[The first nontrivial girth]\label{g7}
Here is a complete calculation at \(g=7\) without subdivision.
Now \(m=n=3\), \(K=5\). Ordinary growth gives \(B_2=9/5\)
and \(B_3=62/25\). Suppose \(b_3<5/2\) and put \(p=2,\ x=b_2\).
By \eqref{ordinary},
\[
 5/2>b_3\ge x+1-(x-1)/(7/2-1)=7/5+3x/5,
\]
so \(9/5\le x<11/6\). We have \(t=1,\ z\ge4/5,\ \delta>3/10\).
There is only one interior group, with \(k=0\) and \(U(1)=1/B_3\).
The two bounds in \eqref{internal} would imply
\[
  2\cdot\frac{62}{25}\cdot\frac3{10}\cdot\frac45
   \le \int_Z J\,\dd\mu
   \le \left(\frac{11}6\right)^2-3+\frac{25}{62}.
\]
The left side exceeds one and the right side is smaller than one.
Thus \(P\ge5\) everywhere, contrary to \eqref{pair}. For larger
girths we supplement this comparison by the contribution of returns.
\end{example}
\subsection{The Contribution of a Single Return}
Consider a point \(w\) of \(T\) with a fixed path of length at most
\(l\) to \(W\), and write \(s=K-l\). From its endpoint let \(z_i\)
be the mass of the boundary \(Z\) reached in \emph{zero} through \(i\)
additional steps. The reason for using zero here is the following
forbidden arc, in which the labels above the arrows are length bounds.
\begin{equation}\label{path}
 w\xrightarrow{\ \le l\ } W
   \xrightarrow{\ \le s-i\ }v\in Z
   \xrightarrow[\text{in }W]{\ \le i\ }u
   \quad\Longrightarrow\quad u\not\to w .
\end{equation}
Indeed a closing arc would give length at most \(l+s+1=g-1\).
Figure~\ref{fig:forbidden} shows why the same return applies for several
choices of \(i\).
\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(383,100)
\small
\color{ink}
\put(6,42){\framebox(52,38){\(w\in T\)}}
\put(107,42){\framebox(54,38){\(v_0\in W\)}}
\put(213,42){\framebox(57,38){\(v\in Z\)}}
\put(320,42){\framebox(57,38){\(u\in W\)}}
\put(58,61){\vector(1,0){49}}
\put(161,61){\vector(1,0){52}}
\put(270,61){\vector(1,0){50}}
\put(58,69){\makebox(49,10){\(\le l\)}}
\put(161,69){\makebox(52,10){\(\le s-i\)}}
\put(270,69){\makebox(50,10){\(\le i\)}}
\put(57,44){\makebox(51,10){\scriptsize return}}
\put(161,44){\makebox(52,10){\scriptsize follow}}
\put(270,44){\makebox(50,10){\scriptsize in \(W\)}}
\color{copper}
\put(348,42){\line(0,-1){23}}
\put(348,19){\line(-1,0){94}}
\put(128,19){\line(-1,0){96}}
\put(32,19){\vector(0,1){23}}
\put(128,11){\makebox(126,16){\small forbidden closing arc}}
\put(315,19){\makebox(0,0){\(\times\)}}
\end{picture}
\caption{A return to \(v_0\) excludes an arc to \(w\) from every
admissible endpoint \(u\). Moving one step from the middle segment to
the last one changes the set of endpoints while preserving the upper
bound \(l+s+1=g-1\) on the length of a closed walk.}
\label{fig:forbidden}
\end{figure}

Write \(e\) for the distance from the endpoint to the interior, allowing
zero and using \(e=s+1\) if it is not reached by time \(s\).
Let \(d\le\delta\). The following two choices specify the allowed walks,
the minimum outgoing mass \(b\) from the interior into \(W\), and a bound
\(R_i\) valid before hitting the interior.
\begin{enumerate}
\item \emph{Local calculation.} Walk within \(W\cup T\). Assume that each
vertex of \(T\) sends at least \(E\in(0,1]\) there. Use \(b=1\) and
\(R_i=\max\{d_+B_i,V_{i,1}(E)-1+d\}\) for \(i>0\).
One can stay within \(W\), or grow in \(W\cup T\) and discard at most
\(1-d\) in \(T\).
\item \emph{Calculation in the whole graph.} After returning, stay in \(W\).
Take \(R_i=d_+B_i\). Either use the original interior and \(b=1\), or
the enlarged interior of \eqref{enlarge}, replacing \(t\) by \(t+f\),
\(b\) by \(1-a\), and \(Z\) by its remaining part.
\end{enumerate}
In both cases put \(R_0=L_0=0\), \(L_i=(b-t/B_i)_+\) for \(i>0\).
Once the interior is reached, if boundary mass at most \(v'\) is
seen, expansion within the interior has outgoing requirement
\((b-v')_+\). Its total mass is only \(t\). This proves
\begin{equation}\label{single}
 z_i\ge w_i(e):=\max\{R_{\max(0,\min(e-1,i))},L_{(i-e)_+}\}.
\end{equation}

\begin{lemma}[Several deadlines]\label{suffix}
For \(j=m,n\), set \(L=(s-e)_+\), \(k=\min(j,L)\) and
\(S_i=\sum_{l'=i}^{k-1}c^{l'-i}z_{s-l'}\). For \(0\le i<k\),
\begin{equation}\label{suffixbound}
 S_i\ge G_{k-i}\left(b-\frac{t}{G_{k-i}+c^{k-i}B_{L-k}}\right)_+ .
\end{equation}
\end{lemma}
\begin{proof}
Follow a shortest path to the interior. From there let \(v_r\) be the
positive ball mass at radius \(r\) within the interior. We have
\[
 v_{r+1}\ge c v_r+b-z_{e+r+1},\qquad
 v_{L-k}\ge B_{L-k}(b-z_{s-k})_+.
\]
For the first inequality choose a vertex with small outgoing mass into
the existing ball, or use the starting point when it is empty.
The second uses the common outgoing requirement through \(L-k\) steps.
Iteration to \(L-i\) yields
\[
 t\ge c^{k-i}B_{L-k}(b-z_{s-k})+G_{k-i}b-S_i.
\]
As \(S_i\ge G_{k-i}z_{s-k}\), this implies \eqref{suffixbound}.
\end{proof}

Set \(s'_k=0\) and backwards take \(s'_i\) to be the larger of the
right side of \eqref{suffixbound} and \(w_{s-i}(e)+cs'_{i+1}\).
These are lower bounds for \(S_i\). The recurrence for \(J_j\) below
uses the opposite order of powers of \(c\). For \(k>0\) the exact change
of weights is
\begin{equation}\label{orientation}
 \sum_{i=0}^{k-1} c^{j-1-i}z_{s-i}
   =c^{j-1}S_0+(1-c^2)\sum_{i=1}^{k-1}c^{j-1-i}S_i.
\end{equation}
Substitute \(z_{s-i}=S_i-cS_{i+1}\) to verify this. All coefficients on
the right are nonnegative. Replace \(S_i\) by \(s'_i\), using zero for
this part if \(k=0\), and add
\(\sum_{i=k}^{\min(s,j)-1}c^{j-1-i}w_{s-i}(e)\). Call the result
\(W_j(s,e)\), and put
\begin{equation}\label{price}
 \phi_s(t,d,b)=\min_e\{W_m(s,e)+W_n(s,e)\}.
\end{equation}
In the local calculation the dependence of \(\phi_s\) on \(E\) through
\(R_i\) is implicit. Take the minimum over
\(e=0,1,\ldots,s+1\), using only \(e=s+1\) if the interior is empty. The same path serves
both radii. We have discarded the term at remaining time zero.

The bound \(\phi_s\) decreases weakly with \(t\) and increases weakly
with \(d,b\). For \(t\ge t_0>0\) it is \(D/t_0\)-Lipschitz in \(t\).
Indeed \((b-t/v')_+\) has Lipschitz constant at most \(1/t_0\)
where \(0\le b\le1\). The recursion gives at most \(G_{k-i}/t_0\)
for \(s'_i\), and \eqref{orientation} gives the asserted sum of weights.

\subsection{From Individual Returns to a Ball Bound}
In this test only, \(M\) denotes the proposed target in \(b_{p+2}+\eta b_{p+1}\ge M\), \(1\le p\le n-2\).
Use \(\eta=0\) for a single ball, and also allow \(\eta=1\) if
\(p=n-2,\ m<n\). Under failure each vertex of \(T\) sends at least
\(\varepsilon=1+y-b_{p+2}\) into \(W\cup T\).
Let \(Y_l\) be the mass in \(T\) unable to reach \(W\) in at most \(l\)
steps while staying in \(T\) until the last step. For \(\varepsilon>0\),
\begin{equation}\label{avoiding}
 Y_0=1-\delta,\qquad
 Y_l\le\min\{Y_{l-1},(Y_{l-1}-\varepsilon)_+/c\}.
\end{equation}
Indeed if the current avoiding set is nonempty, some vertex sends at most
\(Y_l/K\) into it. All its successors in \(W\cup T\) lie in the previous
avoiding set, giving \(\varepsilon\le Y_{l-1}-cY_l\).

\begin{proposition}\label{returnprop}
Assume the local hypotheses through radius \(p+2\).
Let \(r_l\) be nondecreasing, \(r_0=0\), with \(r_l\le1-\delta-Y_l\).
For \(0<E\le\min(1,\varepsilon)\) and \(d\le\delta\),
\begin{equation}\label{retlb}
 \int_Z J\,\dd\mu\ge D\delta z+
 \sum_{l=1}^{K-1}(r_l-r_{l-1})\phi_{K-l}(t,d,1).
\end{equation}
\end{proposition}
\begin{proof}
At time \(l\) assign mass \(r_l-r_{l-1}\) from points already returned
and still unassigned. Fix a witnessing path for each portion.
For \(v\in Z\), let \(k_i(v)\) be the assigned mass able to reach \(v\)
as in \eqref{path}, with \(s=K-l\ge i\). Every point reached from \(v\)
within \(i\) steps in \(W\), including \(v\), misses this mass in \(T\).
Its outgoing mass into \(W\) is at least \(\delta+k_i(v)\).
Applying the subset property within the current ball, using \(v\)
itself when the ball is empty, gives
\begin{equation}\label{Jrec}
 J_{i+1}(v)\ge cJ_i(v)+\delta+k_i(v).
\end{equation}
Expand, integrate and exchange the two finite sums. Each portion
assigned at \(l\) contributes at least \(\phi_{K-l}\) per unit mass
by \eqref{price}.
\end{proof}

\subsection{A Finite Test for Each Improvement}\label{rectangles}
A failed target has \(x,y<M/(1+\eta)\). Begin at their lower bounds
\(\beta_p,\beta_{p+1}\). On a rectangle
\(x\in[u,v), y\in[f,h)\), first raise \(f\) as far as
\(\OO(\beta_{p-1},u;1)\) permits. Put
\[
 d=1+u-h,\qquad d'=1+v-f,\qquad E=1+(1+\eta)f-M .
\]
Then \(d\le\delta\le d'\), \(\varepsilon>E\). We use three tests.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item If \(f\ge h\) or \(\OO(u,f;1)+\eta f\ge M\), the rectangle is
excluded by ordinary growth.
\item For \(E>0,\ f>v\), use Lemma~\ref{spending} one level later.
Writing \(t_0=\beta_p\) and using the new groups at \(p+1\), exclude if
\[
 (B_m+B_n)E(f-v)> C(h,t_0)-(u-t_0)[2+(2-\gamma)t_0].
\]
The latter expression bounds \(C(y,x)\) by its derivative in the second
variable.
\item For \(d'<1,\ 0<E\le1\), start \eqref{avoiding} at \(1-d\) and
use \(E\) in place of \(\varepsilon\), obtaining upper bounds \(\bar Y_l\).
Take \(r_l=(1-d'-\bar Y_l)_+\). By \eqref{retlb} and \eqref{internal},
\begin{equation}\label{compareL}
 \sum_{l=1}^{K-1}(r_l-r_{l-1})\phi_{K-l}(t,d,1)
                 \le C(x,t)-(x-t)Dd .
\end{equation}
Require \(Dd\le\min(2\beta_p,2+t_0)\) with \(t_0=\beta_{p-1}\).
The right side increases weakly with \(x\) and decreases weakly with
\(t\). Evaluate it at \(v,t_0\). On the left use \(t\le(v-1)/c\).
If \(t_0>0\) and
\[
      Dd+D(1-d)/t_0\le 2+(2-\gamma)t_0 ,
\]
we may use \(t_0\) on both sides, since the Lipschitz bound and
\(r_{K-1}\le1-d\) show that the left side decreases no faster than the
right. A strict reverse inequality excludes the rectangle.
\end{enumerate}
Otherwise subdivide. A certified single-ball bound propagates by
\eqref{ordinary}. A joint bound only updates the sum. With conditions
on this root, only its \(\beta_i\) are updated. Without conditions, the
improvements are available for subsequent local calls at other roots.
The certificate computation in Section~\ref{sec:verification} yields
\(P\ge K\) already for \(7\le g\le14\), contradicting \eqref{pair}.
\section{A Single Root with Small Total Excess}\label{sec:pressure}
For this section \(15\le g\le25\). The same computation as before gives
a local bound \(P\ge P_0=K-\sigma\), where \(0<\sigma<1\).
Put
\[
 H=(K-P)_+,\quad Q=(P-K)_+,\qquad
 \lambda=\frac{2(D-A)}A,\qquad h=\frac2A-1 .
\]
Choose a depth \(2\le k_*\le n-2\) and put \(I=K-B_{g-1-k_*}>0\).
By the in-ball bound in Section~\ref{sec:setup}, Lemma~\ref{unified}
applies with \(p_0=k_*\), \(\Phi(u)=u_+\), \(\rho=I\) and no crossing
terms. Its right side is \(I H\). Since the left side is nonnegative,
we obtain a root \(o\) with \(H(o)>0\) such that, writing
\(q_p=\int_{\Lambda_p(o)}Q\,\dd\mu\), we have
\begin{equation}\label{choose}
 S_p=\sum_{i=1}^p q_i,\qquad S_0=0,\qquad S_{k_*}<I H(o).
\end{equation}
We keep this same root throughout. A gain at any of the first \(k_*\)
layers must fit within the single upper bound in \eqref{choose}.

\subsection{Changing Roots at the Boundary}
Use \(W,H_0,Z,T,t,x,z,\delta\) as in Section~\ref{sec:returns}.
Suppose \(0<d_*\le\delta\). Let \(R\subseteq T\) consist of all points
that can return to \(W\) in at most \(n-1\) steps in the whole graph,
and put \(a=\mu(R)\le1-\delta\). Fix such a path for each point of \(R\).
Since \(K-(n-1)=m\), the bound \eqref{price} now has \(s=m\).
After returning we walk only inside \(W\). For \(v\in Z\) let
\[
  \alpha_v=\mu(\out(v)\cap W),\qquad e_v=\mu(\out(v)\cap R),
  \qquad K_v=\sum_{i=0}^{n-1}a_i k_i(v),
\]
with \(k_i\) as in Proposition~\ref{returnprop}. Then
\(e_v\le a-k_0(v)\), \(\alpha_v\ge d_*+k_0(v)\). Keeping the exact
first step in \eqref{Jrec} yields
\begin{equation}\label{firstexact}
 J(v)\ge A\alpha_v+(D-A)d_*+\sum_{i=1}^{n-1}a_i k_i(v).
\end{equation}

Let \(E_0\) consist of vertices of \(Z\) with no successor outside
\(W\cup R\), and write \(f=\mu(E_0)\).
For \(v\in Z\setminus E_0\), delete its arcs into \(W\cup R\)
and increase the mass of one remaining successor by \(\alpha_v+e_v\).
Outgoing mass at \(v\) is restored to one and other outgoing masses
cannot decrease. The local subset property holds for the new balls,
since they omit their root and no vertex was split in this operation.
In particular, increasing the chosen successor's mass does not affect the
subset property. The first step goes to \(T\setminus R\). A walk of length at most
\(n\) that returned to \(W\) would give a path from this first successor
to \(W\) of length at most \(n-1\), contrary to the definition of \(R\). Applying the local joint bound
\(P_0\), subtracting the added mass at most twice and putting back the
original contribution inside \(W\) gives
\begin{equation}\label{outsidegood}
             Q(v)\ge J(v)-2\alpha_v-2e_v-\sigma .
\end{equation}
On \(E_0\) we know \(\alpha_v+e_v=1\) and
\(\alpha_v\ge1-a+k_0(v)\). We use \(Q\ge0\) there.
When \(p=1\), \(W\) has mass one, so \(J(v)\le2\) and
\eqref{outsidegood} is automatic even on \(E_0\). In that case we
treat all vertices by \eqref{outsidegood} and use \(f=0\).

Set
\[
 U_*=\phi_m(t,d_*,1),\qquad
 V_*=\max\{U_*-Df,\ \phi_m(t+f,d_*,1-a)\},
\]
using \(V_*=U_*\) for \(p=1\). The integral of \(K_v\) on \(Z\)
is at least \(aU_*\). On \(Z\setminus E_0\) it is at least \(aV_*\).
Indeed each return loses at most \(f\) at each deadline. Alternatively,
move \(E_0\) into the interior, where its vertices send at least \(1-a\)
into \(W\), and apply \eqref{price} with the new interior.

\begin{lemma}[Boundary excess]\label{excess}
Write \(C=C(x,t)\). We have the bounds below.
\begin{align}
 q_p\ge{}&(\lambda d_*-\sigma)z-hC+a(hU_*+V_*-2z)\notag\\
       &\quad+ f[2-A+\sigma+Aa-(D-A)d_*],\label{q1}\\
 C\ge{}&P_0d_*z,\qquad
 C\ge Dd_*z+aU_*+Af(1-a-d_*)_+ .\label{q3}
\end{align}
For \(p\ge2\) we also have
\begin{align}
 q_p\ge{}&(\lambda d_*-\sigma-2a)(z-f)+(1+h)aV_*\notag\\
 &-h\{C-[2+(2-\gamma)t]f+2a(t+f)\}.\label{q2}
\end{align}
\end{lemma}
\begin{proof}
Add \(hJ(v)\) to \eqref{outsidegood}. As \((1+h)A=2\), the
\(\alpha_v\) terms cancel after using \eqref{firstexact}, and
\(2k_0(v)\) provides exactly the missing first term of \((1+h)K_v\).
Thus on \(Z\setminus E_0\)
\[
 Q(v)+hJ(v)\ge\lambda d_*-\sigma-2a+(1+h)K_v .
\]
On \(E_0\), \eqref{firstexact} gives instead
\(Q(v)+hJ(v)\ge h[A(1-a)+(D-A)d_*]+hK_v\).
Integrate both inequalities and apply \eqref{internal} to obtain
\eqref{q1}. Integrating just the first and using \eqref{enlarge}
gives \eqref{q2}. Finally use \eqref{internal} and integrate
\eqref{firstexact} with
\(\alpha_v\ge k_0(v)+\max\{1-a,d_*\}\) on \(E_0\) for \eqref{q3}.
The term \(A f(1-a-d_*)_+\) therefore counts only the first-step
improvement beyond \(d_*\), with no second charge for the returns.
\end{proof}

\begin{lemma}[Reciprocal degrees on the boundary]\label{reciprocal}
If \(0<\beta\le d_*\), \(P_0\beta\le2+\sigma\) and
\(L=P_0\beta-\sigma-2a>0\), then
\begin{equation}\label{q4}
 q_p\ge\beta[L(g/2-t)-2z].
\end{equation}
\end{lemma}
\begin{proof}
Off \(E_0\), \eqref{outsidegood} and \(J(v)\ge P_0\beta\)
give \(Q(v)\ge L-2\alpha_v\). On \(E_0\), \(L\le2-2a\le2\alpha_v\).
Since \(\alpha_v\ge\beta\) and \(Q\ge0\), in either case
\(Q(v)\ge\beta(L/\alpha_v-2)\). In \eqref{harm} on \(W\), the
contribution of \(H_0\) is exactly \(t\). Integrate to conclude.
\end{proof}

\subsection{Turning Excess into Early Growth}\label{sec:boxes}
For each \(g\) the finite certificate specifies \(L_*>0\) and a strictly
increasing sequence \(M_0=0,M_1=1,M_2,\ldots,M_{k_*+1}\).
We verify by induction that
\begin{equation}\label{prefix}
 b_{p+1}(o)\ge M_{p+1}-S_p/L_*,\qquad 1\le p\le k_* .
\end{equation}
Let \(v=S_{p-1}/L_*,\ r_*=q_p/L_*,\ v_*=I\sigma/L_*\).
Then \(0\le v,r_*\le v_*<1\), \(v=0\) for \(p=1\), and
\(b_i(o)\ge M_i-v\) for \(1\le i\le p\). Define
\[
 X=M_p-v,\quad T_*=M_{p-1}-v,\quad u=x-X,\quad w=t-T_*,
 \]
\[
 z_0=M_p-M_{p-1},\quad d=1+M_p-M_{p+1}.
\]
Under failure of \eqref{prefix}, \(u,w\ge0,\ z=z_0+u-w\), and
\(\delta>d_*=d+u+r_*>0\). The ordinary inequalities
\(b_{p+1}\ge1+cx,\ x\ge1+ct\) give
\[
 X_+=(M_p-d)/c,\quad T_+=(X_+-1)/c,\quad
 u\le X_+-M_p,\quad w\le T_+-M_{p-1}.
\]
Indeed \(x<X_+-v/c,\ t<T_+-v/c^2\). For \(p=1\) put \(u=w=T_+=0\).

Use \(\beta_i=M_i-v\) for the earlier positive group bounds in
\eqref{upperU}. Let \(C_0\) be the larger value of \(C(X,T_*)\)
at \(v=0,v_*\), using only zero at \(p=1\). This bounds all intermediate
values. The part \(X^2-T_*^2-2T_*\) is affine in \(v\), and only the
first group's mass and relative position vary in \eqref{upperU},
with quadratic coefficient \(s_1/2\ge0\). The derivative bound gives
\begin{equation}\label{linearcap}
 C(x,t)\le C_0+2X_+u-\kappa w,\qquad
 \kappa=2+(2-\gamma)(M_{p-1}-v_*),
\end{equation}
where \(\kappa=2\) at \(p=1\).

We spell out the real interval check because the sign of a coefficient
can change within a subdivision. Cover the box of \((u,w,r_*,a,f)\)
with lower endpoints zero and upper endpoints
\[
 (X_+-M_p,\ T_+-M_{p-1},\ v_*,\ 1-d,\ X_+-M_{p-1}).
\]
The first, second and last entries are zero at \(p=1\). On any subbox
use subscripts \(-,+\) for its endpoints, and put
\[
 s=d+u_-+r_{*,-},\quad T'=M_{p-1}+w_+,\quad
 Z_-=\max(z_0+u_--w_+,1-T'/K),\quad Z_+=z_0+u_+-w_- .
\]
Thus \(s\le d_*,\,t\le T',\,Z_-\le z\le Z_+\).
First test \(a+s\le1,\ f\le z,\ Ks\le x,\ x\ge1+ct\), using
\(M_p+u\ge1+c(M_{p-1}+w)\) for the last. Then test \eqref{q3} and
\eqref{q4}, using \eqref{linearcap}, \(\beta=\min(s,(2+\sigma)/P_0)\)
and \(L=P_0\beta-\sigma-2a_+\). The second inequality in \eqref{q3}
is valid with \(s\) in place of \(d_*\). Use
\[
 U'=\phi_m(T',s,1),\qquad V'=\max\{U'-Df_+,\phi_m(T'+f_+,s,1-a_+)\}
\]
with \(V'=U'\) at \(p=1\).

For a coefficient \(b\) and interval \(y\) let
\([b\,;y]=\min(by_-,by_+)\). Define
\begin{align*}
 R(F)={}&(\lambda d-\sigma)z_0-hC_0\\
 &+[\lambda Z_--(D-A)F-2hX_++\lambda d-\sigma\,;u]\\
 &+[h\kappa-(\lambda d-\sigma)\,;w]
   +[\lambda Z_--(D-A)F-L_*\,;r_*].
\end{align*}
Substitute \(d_*=d+u+r_*,\ z=z_0+u-w\) and \eqref{linearcap} into
\eqref{q1} and \eqref{q2}, subtracting \(L_*r_*\).
Lower bounds for the respective right sides after subtraction are
\begin{align*}
 &R(f_+)+[hU'+V'-2Z_+\,;a]+[2-A+\sigma+Aa_--(D-A)d\,;f],\\
 &R(0)+[(1+h)V'-2Z_+-2hT'\,;a]\\
 &\hspace{29mm}+[h\kappa+\sigma-\lambda(d+u_++r_{*,+})+2(1-h)a_-\,;f].
\end{align*}
Here \(0<h<1\). A positive value contradicts \(q_p=L_*r_*\).
At \(p=1\) use only \(R(0)+[(1+h)U'-2Z_+\,;a]\).
The check in Section~\ref{sec:verification} excludes every subbox,
which proves \eqref{prefix}.

\subsection{Closing the Argument at the Chosen Root}
Initially \(H(o)\le H_*=\sigma\). By \eqref{choose} and \eqref{prefix}
we may impose all the lower bounds
\[
 b_i(o)\ge\max\{B_i,M_i-IH_*/L_*\},\qquad 2\le i\le k_*+1 .
\]
Apply Section~\ref{rectangles} under these conditions. A resulting
joint bound \(P'\) replaces \(H_*\) by \(K-P'\). At every repetition
the unconditional table and \(P_0\) stay fixed.

\begin{example}
For \(g=24\) take \(k_*=6,\ L_*=18\) and
\[
 (M_2,\ldots,M_7)=(1.97574,2.95048,3.92262,4.89126,5.85600,6.80894).
\]
The successive upper bounds on the deficit of this root are
\[
 0.13775,\quad0.1044,\quad0.076,\quad0.0519,\quad
 0.0311,\quad0.0132,\quad0.
\]
A smaller deficit allows less excess in the first six layers. This
strengthens the next application of the local result. The last bound
contradicts \(H(o)>0\).
\end{example}
In every row for \(15\le g\le25\) the last bound is zero. Together
with Example~\ref{small} and Section~\ref{rectangles} this proves
Theorem~\ref{main} through \(g=25\).
\section{A Cut with One Exceptional Layer}\label{sec:cut}
We turn to the second way of exploiting a thin layer.
The construction in this section is a version of the walk cuts of
\cite{L,AGKS}. Fractional deletion lets us choose how much of the last
layer to retain. Allowing one earlier exception will let us attach
the exterior of a ball with a different centre.

\paragraph{Notation for the Second-Root Argument.}
From here on write \(M=g-2\) for the mass threshold.
We allow \(K\) to be a weaker order bound, so that the ordinary recurrence
has coefficient \(1-1/K\). The letters \(H,D,c\) below have new local
meanings. We will distinguish ordinary order bounds from an application
of Lemma~\ref{minimal} with \(K=M\) on proper subsets.

Throughout the cut and growth arguments, \(g\ge4\). Take \(K\ge2\) valid at \(g\) and \(H\) valid at \(\lceil g/2\rceil\). Define \(D=2-1/K\) and \(\gamma=1-1/D\).

\begin{lemma}[Deletion]\label{del}
Let \(T\) be a vertex set on whose nonempty subsets the order
inequality with constant \(K\) holds for every positive reweighting.
For any prescribed \(0\le f\le\mu(T)\), we can delete mass \(f\) so that each vertex of \(T\) with any mass
remaining loses at most \(f/K\) outgoing mass to the deletion. Vertices may be split into independent copies.
\end{lemma}
\begin{proof}
Let \(A\) be the adjacency matrix on \(T\), acting by row sums, and let \(\Pi\) be Euclidean projection onto the compact convex set
\(\{d:0\le d_i\le\mu_i,\ \sum_i d_i=f\}\). For \(f>0\), Brouwer's theorem gives a fixed point of \(d\mapsto\Pi(d+Ad)\) on this set. The projection inequality gives \(\langle Ad,z-d\rangle\le0\) for every feasible \(z\). Transferring a small amount from \(i\) to \(j\) shows that \((Ad)_j\le(Ad)_i\) whenever \(d_i>0\) and \(d_j<\mu_j\). On the support of \(d\) use the masses \(d_i\) and the order bound \(K\) to find an \(i\) with \((Ad)_i\le f/K\). Delete \(d\) by splitting vertices. The case \(f=0\) is immediate.
\end{proof}

Let \(L_1,\ldots,L_{j+1}\) be disjoint layers with \(L_1\) nonempty and \(j\ge2\). We use only arcs from each level \(i\le j\) to levels \(1,\ldots,i+1\). Each such vertex must have outgoing mass at least one in these arcs, except possibly at a level \(e\le j-1\) where we require \(0<c\le1\) instead. Write \(\lambda_i=\mu(L_i)\) and \(b_i=\sum_{a\le i}\lambda_a\), with absent indices interpreted as zero. Put \(T=L_j\) and \(A=L_{j-1}\). Delete mass \(f\) from \(T\) by Lemma~\ref{del}, leaving a set \(U'\) of mass \(w=\lambda_j-f\). Write
\[
 z=(c\ \text{if }e=j-1,\ \text{otherwise }1)-f,\qquad
 \rho=1-\lambda_{j+1}-f/K .
\]
\begin{lemma}[Layer cut]\label{cut}
If \(z,\rho>0\), the total retained mass with the following multipliers is at least \(H\).
\begin{enumerate}
\item Use \(1/D\) through \(j-3\), one at \(j-2\), \(1/z\) at \(j-1\), and \(1/\min(z,\rho)\) on \(U'\).
\item If \(f=0\) and \(e\ne j-1\) (including no exception), one can instead use \(1/D\) through \(j-2\), one at \(j-1\), and \(1/\rho\) at \(j\).
\end{enumerate}
In either rule, for an exception \(e\le j-2\) raise the multiplier to at least one at \(e-1\) and at least \(1/c\) at \(e,e+1\). Ignore nonexistent levels. Rule 1 also applies to an arbitrary deletion if \(\rho>0\) is a lower bound for the retained outgoing mass of top vertices.
\end{lemma}
\begin{proof}
Call \(j-1\) in rule 1, and \(e\) if \(e\le j-2\) in either rule, the marked levels. At each marked level and on \(U'\), move every vertex having an out-neighbour at a strictly lower level to one such neighbour. Follow these assignments until a stationary vertex \(h(v)\) is reached. Each move decreases level. In particular all of \(L_1\) stays. Only stationary vertices are vertices of the auxiliary graph. Each retained mass with its multiplier goes to its final host \(h(v)\). Call vertices of multiplier \(1/D\) light. They are stationary and have outgoing mass at least one.

From a stationary \(x\), insert the arc to \(h(v)\) for each retained out-neighbour \(v\). For every light out-neighbour \(v\) of \(x\) insert arcs also to \(h(u)\) for all out-neighbours \(u\) of \(v\). Let \(p(x)\) count marked levels at or below the level of \(x\). Each new arc \(x\to y\) has a realizing walk of length at most \(2+p(x)-p(y)\). Indeed an original step raises \(p\) by at most one. Each move to a host drops \(p\) by at least one, except possibly a move starting on top. A direct step onto the top cannot raise \(p\). For a two-step walk through a light vertex neither step raises \(p\), since that vertex is neither marked nor immediately below a mark. Such a walk cannot end on top. Summing around a cycle gives a closed walk of at most twice its length. Hence the auxiliary girth is at least \(\lceil g/2\rceil\).

A stationary top vertex has retained out-mass at least \(\rho\) on top. At a stationary marked level only that level and its successor can be used. Their multipliers compensate for the guaranteed mass \(z\) or \(c\) as appropriate. For any other stationary \(x\) all its out-neighbours are retained. Let \(X\) be its light out-neighbours and \(a=\mu(X)\). If \(X\) is empty direct arcs suffice. Otherwise some \(v\in X\) has outgoing mass at most \(a/K\) in \(X\). The hosts seen from \(x\) carry all contributions from \(X\cup\out(v)\), of mass at least \(a+1-a/K\) before multiplication. Count this at \(1/D\), plus the extra \(1-1/D\) on non-light out-neighbours of \(x\). This gives at least
\[
 \frac{a+1-a/K}{D}+(1-1/D)(1-a)=1.
\]
Each original vertex contributes separately even if hosts coincide. Apply the order bound \(H\).
\end{proof}

\subsection{Growth from Lower Bounds}
Suppose \(0=\beta_0\le\cdots\le\beta_j\), with \(b_i\ge\beta_i\) and \(\Delta_i=\beta_i-\beta_{i-1}\). The next lower bound is
\begin{equation}\label{step}
 b_{j+1}\ \ge\ \beta_j+1-u.
\end{equation}
Use the smallest of any available candidates for \(u\). For ordinary layers the first two are \(1\) and \(\beta_j/K\). For \(j\ge2\) also use
\begin{equation}\label{easy}
 \frac{t}{g/2-\beta_{j-1}},\qquad
 \frac{t}{H-C-\beta_{j-1}+\gamma\beta_{j-2}},\qquad
 \frac{t}{s-a},
\end{equation}
only for denominators greater than one, where
\[
 t=\Delta_j,\quad a=\Delta_{j-1},\quad
 X=\beta_{j-2}-\gamma\beta_{j-3},\quad s=H-C-X .
\]
Here \(C=0\) ordinarily. Later \(C\) will bound extra cost from an exceptional prefix, and we will omit the first fraction of \eqref{easy}. We can also use the following candidate, for any \(0<z<1\) with
\begin{equation}\label{dil}
 f_0=1-z\le t,\qquad \Gamma=s-a/z>2,\qquad
 d=(t-f_0)/\Gamma<z,\qquad u=f_0/K+d .
\end{equation}

\begin{proof}[Justification of the step]
Write \(r'=b_j-\beta_j\) and \(\delta=1-\lambda_{j+1}\). Failure would give \(\delta>u+r'\). The induced prefix has minimum outgoing mass at least \(\delta\), proving the ordinary order candidate. For the three fractions apply \eqref{harm}, rule 2, or rule 1 with \(f=0\). In each case the last layer has coefficient \(1/\delta\). For fixed total mass, an upper bound for a weighted sum with nondecreasing coefficients follows by replacing every earlier prefix mass by its lower bound, by summation by parts. Thus, with \(s'\) the indicated denominator, we get \(s'\le(t+r')/\delta\), impossible.

For \eqref{dil} let \(v=b_{j-1}-\beta_{j-1}\) and \(T'=\lambda_j=t+r'-v\). Delete \(f=\min(T',(f_0-r')_+)\) and set \(z'=1-f\), \(w=T'-f\). Rule 1 gives
\begin{equation}\label{delcost}
 s\le (a+v)/z'+w/\min(z',\delta-f/K).
\end{equation}
If \(T'\ge(f_0-r')_+\), both denominators are strictly greater than
\(d+r'\). Indeed \(\delta-f/K>d+r'\). If \(r'\le f_0\) use
\(z'=z+r'>d+r'\), and otherwise \(z'=1\ge\delta>d+r'\). Moreover, \(z'\ge z\) and \(w+v\le t-f_0+2r'\). For \(w+v>0\) the right side is strictly below
\(a/z+(t-f_0+2r')/(d+r')\le s\). For \(w+v=0\) it is at most \(a/z<s\).
Otherwise \(\ell=f_0-r'-T'>0\), \(w=0\), \(z'=z+r'+\ell\) and \(v=t-f_0+2r'+\ell\). Now \(sz>a+t-f_0\) and \(s>2\) again contradict \eqref{delcost}. The same proof allows upper estimates for \(X,a,t\), since only
the corresponding upper estimates on \(w+v\) and \(v\) are needed.
In particular the proof never requires a lower bound on the actual
size of the last layer in order to delete the proposed amount.
\end{proof}

\paragraph{Balls and Complementary Radii.}
Trim the outdegree of the given graph to exactly \(r\), assign mass \(1/r\) to each vertex and write \(\mathcal B_i(x)\) for the set at positive distance at most \(i\) from \(x\). These balls give ordinary layers \(\Lambda_i(x)\) up to radius \(g-1\), as no arc needed in the construction can return to \(x\). Write \(b_i(x),\lambda_i(x)\) for ball and layer masses. Let
\[
                 m=\floor{(g-1)/2},\qquad n=\floor{g/2}.
\]
Write \(B_0=0,B_1=1\) and use \eqref{step} successively for lower bounds \(B_i\). An out-ball of radius \(i\) and an in-ball of radius \(g-1-i\) at the same vertex are disjoint. The mean masses of in- and out-balls of any fixed radius are equal by double counting. Consequently \(B_m+B_n\) is a valid order bound at \(g\).

\paragraph{Initialization.}
Start with \(1,2\) at girths \(2,3\) by counting arcs (no loops, then no opposite pairs). In increasing order of \(g\) use at first the bound for \(g-1\) as \(K\), and the bound at \(\lceil g/2\rceil\) as \(H\). Replace \(K\) by \(\max(K,B_m+B_n)\) and recompute for up to twelve passes. No convergence assumption is needed. In the finite calculation we use the resulting \(K\) at \(g\) and recompute \(B\) up to \(g-1\).
\section{Counting with Two Roots}\label{sec:two}
Suppose \(T_0\le M=g-2\). We may use either the uniform weighting
at the end of Section~\ref{sec:cut} or the minimal weighted example
of Lemma~\ref{minimal}. Each vertex has outgoing mass one.
We measure the loss against the cyclic
example and the gain against the universal lower bound. Define
\[
 L(x)=g-1-b_m(x)-b_n(x),\qquad U=g-1-B_m-B_n,\qquad S(x)=U-L(x).
\]
Then \(\E L\ge1\), \(S\ge0\) and \(\E S\le U-1\). We may enlarge \(U\) while keeping \(S=U-L\). In that case the
baseline for every gain calculation is \(g-1-U\). Here \(P\) alone denotes a prefix length, and \(P(x)\) still denotes the sum of ball masses. For any \(1\le P\le n-1\) the total mass of roots \(x\) with \(y\in\mathcal B_P(x)\) is at most \(Q=M-B_{g-1-P}\) by disjointness. Hence
\begin{equation}\label{upper}
 \E_x\sum_{p=1}^P\int_{\Lambda_p(x)} S(y)\,\dd\mu(y)\le Q(U-1).
\end{equation}

This is the endpoint count in Lemma~\ref{unified} for \(\Phi(u)=U-1+u\).
For brevity denote the sum inside the mean by \(Y(x)\). In all the
linear comparisons below we seek a common \(w\ge0\) for which
\begin{equation}\label{targetline}
              Y(x)> Q(U-1)+w(L(x)-1)
\end{equation}
at every root. This contradicts \eqref{oneprinciple} with
\(\rho=Q+w\) and no crossing terms, or directly \eqref{upper}
after averaging.

\paragraph{Deficits.}
Let \(C_j/K\in[0,1]\) be a candidate for \eqref{step} valid for all lower sequences starting at \(1\) with increments in \([0,1]\). We can take \(C_1=1\) and, for \(j\ge2\), use \(\min(1,j/K)\) together with the last fraction of \eqref{easy} and \eqref{dil} at
\[
             a=t=1,\qquad X=(j-3)_+/D+\mathbf1_{j\ge3}.
\]
For \(1\le j<n\) put
\[
 d_j(x)=\min\{C_j,K(1-\lambda_{j+1}(x))_+\},\qquad
 \omega_j=(1+\mathbf1_{j<m})/2 .
\]
Applying both \eqref{step} and the actual layer size at each step gives
\(b_i(x)\ge i-\sum_{j<i}d_j(x)/K\) by induction. Each loss affects
both balls, except that \(j=m\) for even \(g\) affects only \(b_n\).
Adding the two bounds and estimating the losses beyond \(P\) gives
\begin{equation}\label{tail}
 2\sum_{p=1}^P\omega_p d_p(x)\ge K L(x)-T,\qquad
 T=2\sum_{P<j<n}\omega_j C_j .
\end{equation}
Taking \(P=n-1\) sets \(T=0\). Shorter prefixes cost \(T\) but
reduce the in-ball bound \(Q\).

\paragraph{Prefix Bounds.}
For roots with \(L(x)>L_0\), find an upper bound \(X_p\) on \(b_p(x)\). Take \(X_1=1\). For \(p>1\), keep \(B_i\) through \(p-1\), impose a trial lower bound at \(p\) and apply \eqref{step} forwards to \(n\). If the sum at \(m,n\) reaches \(g-1-L_0\), the trial lower bound is impossible. We use a bisection retaining a rejected upper endpoint, starting at the trivial upper bound \(M\). This requires no monotonicity of the numerical search.

Fix \(p\), \(F=\mathcal B_p(x)\), \(A=\Lambda_p(x)\) and \(\alpha(y)=\mu(\out(y)\cap F)\) for \(y\in A\). Write
\[
                   A_0=X_p-B_{p-1},\qquad W=B_{p-1}-\gamma B_{p-2}.
\]
\begin{lemma}[Quantiles]\label{quant}
For \(0\le u<\min(1,A_0)\) the mass on \(A\) with \(\alpha\le a\) is at least \(u\) for either choice below, provided \(a<1\).
\[
 a=u+(X_p-u)/K,\qquad
 a=u+(A_0-u)/s,\quad s=H-B_{p-2}+\gamma B_{p-3}-\frac{B_{p-1}-B_{p-2}}{1-u}.
\]
The second choice requires \(p\ge2\) and \(s>1\).
\end{lemma}
\begin{proof}
Suppose the vertices with \(\alpha\le a\) have total mass \(f<u\).
Delete them. The remaining part of \(F\) is nonempty since \(b_p\ge1\).
Each surviving vertex on the last layer sends more than \(a-f\)
into the retained prefix. All earlier
vertices send at least \(1-f>a-f\) there. For the first choice of
\(a\), the order bound would imply
\[
 X_p-f\ \ge\ b_p-f\ >\ K(a-f)=X_p-f+(K-1)(u-f),
\]
a contradiction. For the second choice use rule 1 with this particular
deletion. The two last multipliers may be bounded above by
\(1/(1-u)\) and \(1/(a-f)\), respectively. Indeed the penultimate
layer retains at least \(1-f\) and \(a-f<1-f\).
To see why one may use \(1/(1-u)\) even when \(a-f>1-u\), first
sum by parts with the ordered coefficients \(1/(1-f),1/(a-f)\)
and only then enlarge the penultimate coefficient. This gives
\[
 H\le B_{p-2}-\gamma B_{p-3}
   +\frac{B_{p-1}-B_{p-2}}{1-u}+\frac{A_0-f}{a-f}<H.
\]
The last step uses \(s(a-f)-(A_0-f)=(s-1)(u-f)>0\).
\end{proof}

\subsection{Expansion from a New Root}
Suppose \(d_p(x)\ge d>0\), \(0<\eta\le d/K\) and \(\alpha=\alpha(y)\in[l,h]\) with \(h<1\). Then every vertex of \(F\) sends at least \(\eta\) inside \(F\). In particular \(\alpha\ge\eta\), so an interval with \(h<\eta\) is impossible. Write \(t=1-h\), \(c=t+\eta\le1\).

\paragraph{Inside.}
Start at \(y\in A\) within the induced subgraph on \(F\) and divide masses by \(\eta\). For cumulative lower bounds \(Y_i\) on these normalized balls we can start at \(Y_1=\max(1,l/\eta)\) and apply the ordinary step.

\paragraph{Outside.}
Let \(Z_1=\out(y)\setminus F\), and grow successive layers by following arcs from \(Z_i\) and excluding \(F\) and the layers already seen. Append these layers after the original levels through \(p\). There is one exceptional level \(p\). Indeed the out-neighbours of any vertex of \(A\) outside \(F\) belong to \(\Lambda_{p+1}(x)\), which contains \(Z_1\) and has mass at most \(1-\eta\). Hence every vertex on level \(p\) sends at least \(\mu(Z_1)+\eta\) into \(F\cup Z_1\). In particular this is at least \(c\). The new layers require no other exception.

Let \(z_i\) denote lower bounds on the cumulative mass of the outside layers, with \(z_0=0\), \(z_1=t\). To obtain \(z_2=t+1-u\) put \(s_0=H-W\) and let \(u\) be the minimum of \(1\) and the available candidates below.
\begin{align}
 & (X_p+t)/K\quad\text{if less than }c,\qquad
 t/(s_0-A_0/c)\quad\text{if the denominator exceeds one},\nonumber\\
 & (t-w)/K+w/\bigl(s_0-A_0/(w+\eta)\bigr)
 \quad\text{if }0<w<t\text{ and the latter denominator exceeds one}.
 \label{first}
\end{align}
To check these, write \(\mu(Z_1)=t+r'\). Failure implies \(1-\mu(Z_2)>u+r'\). For the first candidate, every vertex of \(F\cup Z_1\) sends strictly more than \(u+r'\) into that set. This contradicts its mass at most \(X_p+t+r'\) and the order bound \(K\). For the second, rule 1 with no deletion yields
\[
 s_0\le A_0/c+(t+r')/\min(c+r',1-\mu(Z_2)).
\]
Both terms in the minimum exceed \(u+r'\) since \(c>t\ge u\). This contradicts \(s_0-A_0/c>1\) and the value of \(u\). For the third delete \(\mu(Z_1)-w\) from \(Z_1\). The predecessor retains at least \(w+\eta\) and the top retains more than \(w/(s_0-A_0/(w+\eta))\). Estimating the old prefix by summation by parts gives a contradiction.

\paragraph{Later Steps.}
For \(j\ge2\) apply \eqref{step} to \(z_i\) using the two layer cuts, with
\begin{equation}\label{core}
 C=W+A_0/c+(1-l)(1/c-1/D).
\end{equation}
The cost through level \(p\) is at most \(W+A_0/c\) by summation by parts. Level \(p+1\) costs at most \((1-l)(1/c-1/D)\) extra since its original multiplier is at least \(1/D\). We omit \eqref{harm} here. Replace the ordinary order candidate by
\[
 (z_j+J)/K,\quad J=(X_p+1-l)/c-(1-l),
 \qquad\text{and also }(X_p+z_j)/K\ \text{if }(X_p+z_j+1)/K\le c .
\]
Indeed multiplying the masses of \(F\cup Z_1\) by \(1/c\) compensates for the exception at \(p\), at the displayed cost. In the second case failure requires an overshoot \(r'<1\) of the actual outside prefix over \(z_j\), and the unscaled order bound suffices, since \(c\ge(X_p+z_j+1)/K\).

\paragraph{Combining the Balls.}
The inside and outside sets are disjoint and both are reached within \(i\) steps of \(y\). Starting at \(\beta_1=1\), take \(\beta_{i+1}\) to be the larger of the ordinary step at \(y\) and \(\eta Y_{i+1}+z_{i+1}\). We obtain a lower bound for \(S(y)\) by clipping \(\beta_m+\beta_n-B_m-B_n\) to \([0,U]\). On impossible intervals use \(U\) and when \(d=0\) or \(h=1\) one can use zero.

\subsection{Integrating the Gains}\label{sec:integrate}
We describe the calculation so its logic can be checked independently of the code. All comparisons certify sufficient conditions only.

\paragraph{Integration.}
Fix a lower cutoff \(L_0\) for \(L(x)\) and use its \(X_p\). At \(i=0,\ldots,N_a-1\) use Lemma~\ref{quant} at \(u_i\) equal to \(i/N_a\) rounded up to the working grid. Use the best available upper endpoint \(a_i\) for \(\alpha\), make these endpoints nondecreasing by taking running maxima, and stop at the first unavailable endpoint or at one. For fixed \(d>0\) compute the gain bound on each consecutive interval starting at zero. Let \(G_i\) be the running minimum through \(a_i\). Then
\[
     J_p(d)=\frac1{N_a}\sum_{i\ge1}G_i
          \ \le\ \int_{\Lambda_p(x)} S(y)\,\dd\mu(y)
           \quad\text{if }d_p(x)\ge d .
\]
Indeed \(\mu\{y\in A:S(y)\ge G_i\}\ge i/N_a\), so we may integrate these successive quantile bounds. Set \(J_p(0)=0\).

\paragraph{One Comparison for All Prefix Lengths.}
Divide \([0,C_p]\) into \(N_d\) equal parts, rounding endpoints
outwards. For \(v\in\{0,1/400,\ldots,400/400\}\) define
\[
 c_p(v;L_0)=\max_{\text{parts }[a,b]}
       \bigl(v\omega_p b-J_p(a)\bigr)_+,\qquad
 C(v;L_0)=\sum_{p\le P}c_p(v;L_0).
\]
For the part containing \(d_p(x)\), its left endpoint gives a valid
lower bound \(J_p(a)\) and its right endpoint bounds the loss.
Thus the integral for layer \(p\) is at least
\(v\omega_p d_p(x)-c_p(v;L_0)\). By \eqref{tail},
\begin{equation}\label{line}
 Y(x)\ge \tfrac v2(KL(x)-T)-C(v;L_0)\qquad(L(x)>L_0).
\end{equation}

\begin{lemma}[Common comparison line]\label{common}
Fix \(P\), set \(q=Q(U-1)\), and choose \(w\ge0\).
Partition \((-\infty,U]\) at \(l_1<\cdots<l_t<U\).
Suppose \(w(1-l_1)>q\) and on each remaining interval
\((l,h]\) some \(v\) satisfies
\begin{equation}\label{slice}
 \tfrac v2(K-T)-C(v;l)-q+
 \left(\tfrac{vK}2-w\right)
 \begin{cases} l-1,&vK/2\ge w,\\ h-1,&vK/2<w\end{cases}>0 .
\end{equation}
Then there is no counterexample.
\end{lemma}
\begin{proof}
On the first interval \(Y\ge0\) suffices for \eqref{targetline}.
On each later interval use \eqref{line} with \(L_0=l\). The difference
between the resulting line and \(q+w(L-1)\) is affine. Its infimum
is at the indicated endpoint, taking the one-sided limit if necessary.
Thus \eqref{targetline} holds at every root with the same \(w\),
contradicting Lemma~\ref{unified}.
\end{proof}

The single-cutoff calculation is the special case \(t=1\),
\(l_1=L_0,\ w=vK/2\). The two strict tests reduce to
\begin{equation}\label{singleline}
 \frac{v(K-T)}2-\max\left\{C(v;L_0),\frac v2(KL_0-T)_+\right\}
             -Q(U-1)>0 .
\end{equation}
The positive part is harmless since \(C\ge0\).

\subsection{The Range from 93 to 499}\label{finite93}
Use the initialization of Section~\ref{sec:cut} and \(P<m\), so
\(\omega_p=1\) on the prefix. All rows except \(g=94\) use
\eqref{singleline}. At \(94\) use Lemma~\ref{common} with the
following cutoffs below \(U\),
\[
       .55,\ .70,\ .80,\ .87,\ .92,\ .96,\ 1,\ 1.04,\ 1.10,\ 1.18 .
\]

Run \texttt{python3 run.py} in \code{check/large}. The file \texttt{verify.cpp} uses integer units of \(10^{-7}\) with widened products. Mass lower bounds and gains are rounded down, costs and losses up, and \(\gamma\) down. Throughout each pass use the same increased light multiplier \(1-\gamma_{\rm rounded}\) in both the base cost and the surcharge \eqref{core}. Increasing a light multiplier preserves the cut bound with the same arcs. In particular \(\eta\) is rounded down from \(d/K\) and the endpoints of deficit bins are rounded outwards. Floating point is used only to propose \(z\) in \eqref{dil}. The hypotheses and conclusion for the proposed rational are evaluated by integer arithmetic. The several-interval test uses a common slope given by \(K i/1000\) rounded down, \(1\le i\le1000\). Signed divisions in this test receive one extra unit of outward rounding.

\begin{center}\small
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{}}\toprule
\(g\) & \(N_a\) & \(N_d\) & \(100L_0\) & \(g\) & \(N_a\) & \(N_d\) & \(100L_0\)\\ \midrule
93 &105&130&72 &115--134&19&24&65\\
94 &170&215&multi &135--179&11&16&65\\
95 &60&84&75 &180--259&7&10&60\\
96 &170&200&74 &260--389&5&7&55\\
97--104 &60&84&75 &390--499&4&6&60\\
105--114&37&48&72 &&&&\\ \bottomrule
\end{tabular}
\end{center}
All \(407\) lines of \texttt{results.txt} have a strictly positive final margin. The smallest is \(.1394187\) at \(g=94\). This margin concerns only the averaging inequality. Each row starts with \(g\), \(K\), \(H\), \(U\), \(N_a\), \(N_d\) and \(100L_0\) (100 selects multiple intervals). These are followed by \(P\), the slope index, the margin and the verdict. The fields \(K,H,U\) and the margin are in the stated integer units. This gives Theorem~\ref{main} for \(93\le g\le499\).
\section{Refining the Same Comparison at Intermediate Girths}\label{sec:middle}
For \(26\le g\le92\) we keep the two roots and the same averaging
inequality. We need more accurate values at two points of the argument.
First, we improve the table of ordinary balls used at both roots.
Second, when estimating the exterior from the new root, we pay for only
the part of the old ball that the new root has seen. We present the common
rules first. Additional lower bounds may always be omitted.

\subsection{Preparing the Local Tables}\label{sec:profiles}
Let \(\Theta_h\) denote any certified order bound at girth \(h\).
Use \(\Theta_2=1,\Theta_3=2\), and
\(\Theta_4=2.886\) from the triangle theorem of
Hladký, Král' and Norin \cite[Theorem 1.2]{HKN},
since \(2.886\cdot0.3465<1\).
In addition to the candidates in Section~\ref{sec:cut} we use one
further cut. In the formula below \(n\) is temporarily a strip width.

For \(2\le n<j\) use also the loss
\[
 \frac{\beta_j-\beta_{j-n}}{\Theta_{g-\lfloor g/(n+1)\rfloor}-\beta_{j-n}}
\]
when the denominator exceeds one. This is the strip cut in AGKS, Corollary 7.5. For clarity it applies to arbitrary layers here. In the prefix through \(j\), give its last \(n\) levels multiplier \(1/\delta\) if \(\delta=1-\lambda_{j+1}>0\). A top vertex seeing a level at most \(j-n\) gets arcs to all out-neighbours of such a neighbour, which remain inside. Other top vertices see retained mass at least \(\delta\) entirely in the enlarged levels. A shortcut drops at least \(n-1\) levels, so at most \(\lfloor a/n\rfloor\) of the arcs of a cycle of length \(a\) are shortcuts. Expanding them gives the indicated girth. Apply the order bound and the argument of \eqref{easy}.

Denote the resulting step by \(O_g(j,\beta)\). Write \(B_g(0)=0,B_g(1)=1\), then iterate the step through radius \(g-1\) for \(3\le g\le92\). Only the first step occurs at \(g=3\). These are lower bounds on ball masses in a graph with minimum out-mass one. For actual out-balls the layer condition is automatic. No arc from a level at most \(g-2\) can return to the root. For ordinary order bounds the same estimates apply locally through radius \(i\) if only vertices at distance less than \(i\) are required to have outgoing mass at least one (AGKS, Lemma 6.7). Indeed one can send vertices at distance at least \(i\) to a new disjoint long cycle of vertices of mass one. The new cycle cannot create a short cycle through old vertices. This justifies local use also after later improvements to \(B_g\).

\subsection{Coverage Across Two Consecutive Layers}
For a fixed \(g\ge8\) take \(K=\Theta_g\), \(H=\Theta_{\lceil g/2\rceil}\), \(q=1-1/K\), and \(B_i=B_g(i)\), with \(B_i=0\) for \(i\le0\). The input digraph may have positive vertex masses and minimum out-mass at least one. Fix a root and put \(b_i=\mu(\mathcal B_i)\), \(\Lambda_i=\mathcal B_i\setminus\mathcal B_{i-1}\). For \(1\le j\le\lfloor g/2\rfloor-2\) abbreviate
\[
             P=\Lambda_j,\qquad T=\Lambda_{j+1}.
\]
The rectangle test supplies bounds
\begin{equation}\label{box}
 b_j\le x,\qquad \mu(P)\le a=x-B_{j-1},\qquad
 0<\mu(T)\le b,\qquad \mu(\Lambda_{j+2})<1-d .
\end{equation}
We only test \(d>0\) and \(Kd>b\), with \(x\le g/2\). A vertex \(u\in P\) covers \(v\in T\) in \(L\) steps if some walk from \(u\) to \(v\) has length at most \(L\) and stays in \(P\) before its last vertex. Let \(y_L(u)\) be the mass covered and put
\[
                   m_L(v)=a-\mu\{u\in P:u\text{ covers }v\}.
\]
Use scaled mass \(\hat\mu=b\mu/\mu(T)\) on targets for selections and calculations confined to \(T\). The values \(y_L\) still use original mass. A selection is a fraction of each target, of total scaled mass \(r'\) between \(0\) and \(b\).

\paragraph{Coverage at Successive Ranks.}
Form an ordered list of vertices in \(P\), splitting as needed. Write \(f\) for the mass already listed. The next member is to send at least \(f+\psi(f)\) into the targets and earlier list members together. For \(0\le f<\min(1,a)\) choose \(\psi(f)\) to be \(1-f\) minus the least applicable loss in the following list.
\begin{align}
 & (x-f)/K,\qquad
 \frac{x-c-f}{\Theta_{g-\lfloor g/(n+1)\rfloor}-c},
 \quad 1\le n<j,\quad c=B_{j-1-n}, \nonumber\\
 & \frac{a-f}{s},\qquad
 s=\max(g/2-B_{j-2},H-B_{j-2}+\gamma B_{j-3})
                  -\frac{B_{j-1}-B_{j-2}}{1-f},\qquad j\ge2. \label{psi}
\end{align}
Require denominators at least one. Stop at a nonpositive bound. At a right endpoint \(f=a<1\) use the left limit. Each positive candidate for \(\psi\) is nonincreasing up to the point at which it is dropped. For the last one this follows by differentiating, since \(s\ge1\) and \(s'\le0\).

To see the list can continue, delete the already listed mass from \(P\). If no remaining vertex qualifies, every remaining top vertex sends strictly more than the chosen loss \(u<1-f\) inside. The preceding level retains at least \(1-f\). The order bound and the strip cut of AGKS, Proposition 7.3 (top two levels affected), prove the first two candidates. For the latter cut use a common retained lower bound strictly between \(u\) and the minimum retained out-mass on the two affected levels, at most one. The strip of enlarged masses begins at \(j-n\). For the last candidate use \eqref{harm} or rule 1 of Lemma~\ref{cut} with arbitrary deletion, \(z=1-f\) and \(\rho\) strictly between \(u\) and \(1-f\), no larger than the retained top out-mass. Summation by parts bounds the cost by
\[
 B_{j-2}-\gamma B_{j-3}+
 \frac{B_{j-1}-B_{j-2}}{1-f}+\frac{a-f}{\rho}
\]
in the cut, and by the same expression with \(\gamma=0\) in \eqref{harm}. This is contradictory for the selected candidate. Even if \(P\) were exhausted the prefix would still be nonempty since \(f<1\), and the same upper estimates with \(a-f>0\) give the contradiction.

The program uses equal rank intervals of width \(\Delta\) rounded down from \(a/N_{\rm rank}\). It tests right endpoints, stopping at the first zero and never using a bound on an unlisted tail. Number the retained intervals from zero. Let \(v_{1,i}\) be the running minimum of the resulting bounds through interval \(i\). Recursively one may take
\begin{equation}\label{rank}
 v_{L+1,i}=\max_{0\le p\le i}
  \min\{v_{1,i}+p\Delta,\ v_{L,p-1}\},\quad v_{L,-1}=+\infty
\end{equation}
followed by running minima. Indeed a vertex either sees a member of the first \(p\) intervals, or its mass sent to earlier list members is at most \(f-p\Delta\). Thus \(y_L\ge v_{L,i}\) on interval \(i\). This is a discrete form of AGKS, Lemma 9.4. It suffices to try any \(p\) in \eqref{rank}. Splits can be realized successively, cutting the final vertex of each interval and keeping any remainder available. The resulting copies have the same targets and paths, with no arcs between copies of the same vertex.

\paragraph{Integrated Coverage.}
Put \(l=b-r'\). The scaled mass of selected targets covered, integrated over \(P\), is at least
\[
       I(b),\qquad I(t)=\Delta\sum_i(\min(t,v_{L,i})-l)_+ .
\]
Indeed the unselected mass in the original scale is at most \(l\). If \(b<1\) and \(x<g/2\), one can also use
\[
 E=(1-b)\bigl((1-l)(g/2-x)-al\bigr),\qquad
 \frac{(1-t)E+r'I(t)}{1-l}\quad (l\le t\le b,\ E>0).
\]
These are the inequalities in AGKS, Lemmas 9.3 and 9.5, multiplied by \(b\). For the second apply the pointwise inequality in their proof of Lemma 9.5 to \(y_L\), using the integral bound \(I(t)\) here. For clarity, if \(Y=y_L(u)\), the pointwise inequality used here is
\[
 (Y-l)_+\ge
 \frac{(1-b)(1-t)}{1-l}
 \left((1-l)\frac{Y}{1-Y}-l\right)
 +\frac{b-l}{1-l}(\min(Y,t)-l)_+ .
\]
It follows by considering \(Y\le l\), \(l\le Y\le t\) and
\(t\le Y\le b\). In the last interval the right side is convex
and agrees with the left side at both endpoints. On \(F_j\), apply
\eqref{harm} with outgoing mass at least one below the last layer
and at least \(1-Y\) there. This yields
\(\int_P Y/(1-Y)\,\dd\mu\ge g/2-x\).
Integrating the display proves the asserted estimate without an
interpolation hypothesis. If \(x=g/2\), then \(E\le0\) and the extra
test is unnecessary. The checker takes the best available bound,
denoted by \(C_L(r')\).

\subsection{How Many Targets Must Miss Predecessors?}\label{sec:deep}
\paragraph{Deep Returns.}
We record the precise inputs from AGKS, Lemma 8.6, so the calculation is reproducible. If a target reaches \(\mathcal B_{j-1}\) within \(k\) steps, then \(m_L\ge M_{J}\), where \(J=L+k<g\). The case \(j=1\) is vacuous and we set \(M_J=a\). For \(j\ge2\) put \(h=g-J\), \(b'=B_{j-1}\), \(z=B_{j-2}\), \(h_n(u)=u-\lfloor u/(n+1)\rfloor\). Take the maximum of zero and the quantities below, capped at \(a\).
\[
 \frac{T'-x}{T'-x+(x-c-1)_+}\quad(T'>x),\qquad
 \frac{T'-b'}{\max(1,T'-c)}\quad(T'>b',\ h\ge3).
\]
For the first fraction take \((T',c)\) equal to \((\Theta_h,0)\), \((h/2,z)\), or \((\Theta_{h_n(h)},B_{j-1-n})\) with \(1\le n<j\). When the strip mass upper bound \(x-c\) is below one it may be enlarged to one. For the second take
\[
 (\Theta_{h-1},0),\quad (B_{g}(h-1),0),\quad ((h-1)/2,z)
\]
or use \(c=B_{j-1-n}\) with \(T'=\Theta_{h_n(h-1)}\) or \(T'=B_{h_n(g)}(\min(h_n(h-1),h_n(g)-1))\). Omit undefined order bounds at indices below two and reciprocal bounds with girth below three. These omitted reciprocal bounds cannot contribute since \(b^\prime\ge1\). These are respectively the strip, reciprocal and local-ball alternatives of that lemma. They express the cost of replacing vertices that can reach a common target by walks through its return vertex.

\paragraph{First Returns from a Set.}
A first return from a target is a walk staying in \(T\) until it first enters \(\mathcal B_j\). Let \(A_h\) be a lower bound for the scaled mass of targets with a first return of length at most \(h\). Put \(F_h=\min(b,(Kd-b)(q^{-h}-1))\).

\begin{lemma}\label{return}
We may take \(A_h\ge\max(A_{h-1},F_h)\), starting at \(A_0=0\). If \(d B_h>b\) we may set \(A_h=b\). For \(0<u\le b\) start \(\beta_1=u/d\) and use \(O_{g}\) for \(h\) steps. If \(d\beta_{h+1}>b\), then \(A_h\) can be raised to \(b-u\).
\end{lemma}
\begin{proof}
Let \(X\) be a nonempty set of targets with no first return within \(h\). Grow \(X_i\) from \(X_0=X\) by adjoining all out-neighbours inside \(T\) for \(i=1,\ldots,h\). At each step every vertex in \(X_{i-1}\) sends at least \(d\) into \(T\) even before scaling, by \eqref{box}. Taking a vertex of internal mass at most \(\hat\mu(X_{i-1})/K\) gives
\begin{equation}\label{basic}
 \hat\mu(X_i)\ge q\hat\mu(X_{i-1})+d .
\end{equation}
Iteration and \(\hat\mu(X_h)\le b\) give \(F_h\). Starting at any single vertex of \(X\) gives \(\hat\mu(X_h)\ge dB_h\) by the local ball bound. Finally start with the entire set \(X\) of mass at least \(u\). Take \(X_0,X_1\setminus X_0,\ldots,X_h\setminus X_{h-1}\) as layers in the graph induced by \(T\), using masses \(\hat\mu/d\). Each vertex before the last layer has outgoing mass at least one into the allowed levels. Consequently \(d\beta_{h+1}\le b\). This proves the last assertion.
\end{proof}

This use of the full growth rule for an initial set of arbitrary mass strengthens the basic first-return test. The checker bisects in \(u\) and keeps only a rejected upper endpoint or the prior upper bound \(b-A_{h-1}\).

\paragraph{Combining Returns with Coverage.}
Fix \(h,l'\ge1\) and \(k=h+l'\) with \(k+L<g\). Choose \(0<z\le\min(M_{k+L},B_{l'})\) and put
\[
 \eta=(b-1+z/B_{l'})_+,\qquad
 \nu=\hat\mu\{v:m_L(v)\ge z\}.
\]
Call a vertex of \(P\) heavy if it sends more than \(b-\eta\) into \(T\) in original mass. Let \(E_s\) be the targets that can reach a heavy vertex in at most \(s-1\) steps, and \(e_s=\hat\mu(E_s)\). For \(2s<g\),
\[
 e_s\le D_s=\eta\,\Theta_{\lceil g/s\rceil}/(\Theta_{\lceil g/s\rceil}-1).
\]
Indeed join each member of \(E_s\) to the targets in \(E_s\) seen from one witnessing heavy vertex. Each such row misses at most \(\eta\) in scaled mass, since it sees more than \(b-\eta\) even before scaling. The new girth is at least \(\lceil g/s\rceil\). This is the exceptional-set argument of Liu \cite[Lemma 4.2]{L} in the form of AGKS
\cite[Lemma 10.3(a)]{AGKS}.

A target outside \(E_k\) with \(m_L<z\) cannot have a first return of length at most \(h\). Otherwise the return ends at some \(u\in P\), since reaching \(\mathcal B_{j-1}\) within \(k\) is impossible. Grow from \(u\) inside \(P\) for \(l'\) steps. Every vertex expanded has no earlier exit into \(\mathcal B_{j-1}\) and is not heavy. Its internal out-mass is at least \(1-b+\eta\ge z/B_{l'}\). Thus at least mass \(z\) of \(P\) is reached. None of it covers the starting target, since \(k+L<g\). This contradicts \(m_L<z\).

Hence \(\nu\ge A_h\) if \(\eta=0\), and \(\nu\ge A_h-D_k\) for \(2k<g\). For \(s=k+ih\) with \(2s<g\), \(i\ge0\), we use in addition
\begin{equation}\label{deadline}
  \nu\ge\min\{b-D_s,\ F_h-D_s/(1+q^{-h}+\cdots+q^{-ih})\}.
\end{equation}
To prove it suppose \(\nu<b-D_s\). For \(s'=k,k+h,\ldots,s\), the set of targets outside \(E_{s'}\) with \(m_L<z\) is nonempty and has mass at least \(b-\nu-e_{s'}\). After \(h\) steps as in \eqref{basic} it still avoids \(E_{s'-h}\) if \(s'>k\). Thus
\[
 e_{s'}\ge F_h-\nu+q^{-h}e_{s'-h}
\]
with the final term omitted at \(s'=k\). Summing the geometric progression proves \eqref{deadline}. Retaining its geometric factor slightly sharpens the linear estimate in AGKS, Lemma 10.6.

\paragraph{Bounding the Mass That Can Come Back.}
For \(g=8,9,10,11,12,13,14\) we try an additional estimate in the spirit of AGKS, Lemma 10.5. Suppose \(b<1\). Write \(\delta_0=1-b\). Fix \(1\le k<g-L\) and \(0<z\le M_{k+L}\), and let \(\nu\) again be the scaled mass of targets with \(m_L\ge z\). For \(0\le t<k\) put
\[
 V_t=K\delta_0(1-q^t),\qquad
 W_t=\begin{cases}
  0 &\text{if }\delta_0 B_t\ge z,\\
  (z-V_t)_+/q^t &\text{otherwise}.
 \end{cases}
\]
\begin{lemma}\label{late}
For every \(1\le p\le k\),
\[
   \nu\ \ge\ \min\left\{b,\ \sum_{i=1}^p q^{-i}\bigl(d-W_{k-i}-b/K\bigr)\right\}.
\]
\end{lemma}
\begin{proof}
Start with \(X_0=\{v\in T:m_L(v)<z\}\) and grow by adjoining out-neighbours inside \(T\). If \(X_0\) is empty the claim holds. Otherwise, given \(y\in X_{i-1}\), choose a starting target \(v\in X_0\) reaching \(y\) in at most \(i-1\) steps. No vertex of \(\mathcal B_{j-1}\) is reachable from \(v\) within \(k\) steps, by the deep-return estimate.

Take \(S=\out(y)\cap P\) and set \(t=k-i\). Starting with \(S\), grow inside \(P\) for \(t\) steps, each time adjoining all out-neighbours in \(P\). Every vertex expanded has internal out-mass at least \(1-b=\delta_0\), since it cannot reach a lower layer in the next step. Every vertex of the final union is reachable from \(v\) in at most \(k\) steps and hence cannot cover \(v\) in \(L\) steps. Its total mass is bounded by \(m_L(v)<z\). If \(S\) is nonempty, the local ball bound gives mass at least \(\delta_0 B_t\), and iteration of the unscaled version of \eqref{basic} gives at least \(q^t\mu(S)+V_t\). Consequently, whether or not \(S\) is empty, \(\mu(S)\le W_t\).

In view of \eqref{box}, each such \(y\) sends at least \(d-W_t\) into \(T\), also after scaling. Thus \(\hat\mu(X_i)\ge q\hat\mu(X_{i-1})+d-W_{k-i}\). Subtract \(b\) on both sides, divide by \(q^i\) and telescope from \(\hat\mu(X_0)=b-\nu\) to \(\hat\mu(X_p)\le b\).
\end{proof}
The program tries eight multiples of \(M_{k+L}/8\) up to \(M_{k+L}\) and the first six multiples of \(\delta_0/2\) capped at \(M_{k+L}\). It stops a sum when a term can no longer be certified positive. This is a choice of prefixes of a valid inequality.

\paragraph{Exclusion.}
For each \(L=1,\ldots,8\) try all \(k,h\) above. With \(m=\min(M_{k+L},B_{l'})\) use the positive choices \(z=m,m/2,\min(m,B_{l'}(1-b)_+)\). The verifier takes rounded-down values and rounds \(\eta\) upwards. Form pairs \((z_i,r_i)\) of heights and certified lower bounds on \(\nu\). Sort by decreasing height and retain only strict increases of \(r_i\) from \(r_0=0\). Then for every retained pair
\begin{equation}\label{compare}
 C_L(r_i)+\sum_{u=1}^i z_u(r_u-r_{u-1})\le ar_i .
\end{equation}
The inequality also holds for the full list followed by \((0,b)\). Indeed select the targets with the largest missed masses, taking the last one fractionally. The covered and missed contributions add to \(ar_i\) by definition. A strict violation excludes the rectangle. This is the comparison of AGKS, Lemma 9.2, in scaled mass.

\subsection{Testing the Profile Entries}\label{sec:testing}
\paragraph{Verification of an Individual Entry.}
To raise \(B_{j+2}\) to \(t\le g/2\), suppose \(b_{j+2}<t\). Cover the possible \((b_j,b_{j+1})\) by the closed rectangle \([B_j,t]\times[B_{j+1},t]\). On a subrectangle \([x_-,x_+]\times[y_-,y_+]\) exclude it if \(y_+<x_-\), \(y_-\ge t\), or the ordinary step from \(x_-\) gives more than \(y_+\). Exclude it also if the same step from \(x_-,\max(x_-,y_-)\) gives at least \(t\), using the stored earlier bounds. Otherwise apply \eqref{box} with
\[
    x=x_+,\qquad a=x_+-B_{j-1},\qquad b=y_+-x_-,\qquad d=1-t+y_- .
\]
The relevant layers are nonempty since \(b_{j+1}<t\le g/2\le K\) and an empty layer would give a closed earlier prefix. A rectangle not yet excluded is bisected along its longer side. If any branch reaches its limit without exclusion the verifier reports failure.

\paragraph{Two Radii at Once.}
For even \(g=2n\) we also use the joint test of AGKS, Lemma 11.2. Take \(j=n-2\). Suppose \(b_{n-1}+b_n<A\). Then \(b_j\le b_{j+1}<A/2\), so both initial upper endpoints can be taken as \(A/2\) rounded up. On each subrectangle take \(t=A-y_-\), since \(b_n<A-b_{n-1}\le t\). Everything else is unchanged. In this test nonemptiness through level \(j+1\) follows already from \(b_{j+1}<A/2<K\). In particular the harmonic coverage estimate is used only for \(x\le g/2\). The strict inequality used for the last layer is preserved by these choices.

\paragraph{Order of the Computation.}
Starting with \(\Theta_2=1\), process \(g=3,\ldots,92\) in increasing order. At \(3,4\) start with the bounds just specified. For later girths start with \(\Theta_{g-1}\), which is valid by inclusion of graph classes. Run up to twelve iterations of the ordinary growth step through radius \(g-1\), raising \(K=\Theta_g\) each time to at least \(B_m+B_n\). Stop early if \(K\) does not change. At \(g=7\), also raise \(K\) to at least \(\Theta_4 B_2\). Indeed joining all pairs at directed distances one or two gives a graph of girth at least four, by expanding a cycle back to a walk.

Further passes are stored in \texttt{plans} in the verifier. Each gives a girth, a number of rank intervals, a target \(A\) for the pair, and targets in order for \(B_3,\ldots,B_n\). First refresh the ordinary growth bounds, always retaining the larger of two valid bounds. In order of radius, try the ordinary step again and prove each requested improvement by the rectangle test if necessary. If \(B_m+B_n\) falls short of \(A\), require the joint test above. Then update \(\Theta_g\) by the complementary-ball argument. At every stage only bounds already proved are used. The program checks these proposals directly. The search that found them plays no role in the proof.

\subsection{Upper Bounds at Either Root}
Use \eqref{tail} with the same caps \(C_p\) as in Section~\ref{sec:two}.
When a joint lower bound \(A\) is available, take
\(U=g-1-\max\{B_m+B_n,A\}\) and use \(g-1-U\) as the baseline
in computing the gain. This permits stronger lower bounds without
changing the comparison. We now apply the prefix test at both roots.
For \(L(x)>L_0\), use 28 bisections between \(B_p\) and \(M\)
to find \(X_p\), keeping the maximum with each \(B_i\) when growing
a trial value. At the second root \(y\), the hypothesis \(S(y)<W\)
gives the same procedure with cutoff \(U-W\). Denote these upper
bounds by \(\widehat b_i\).

\subsection{Expansion Through a Subset of the Old Ball}
Fix \(x\) with \(L(x)>L_0\), \(p\le P\), \(F=\mathcal B_p(x)\) and
\(y\in\Lambda_p(x)\). Suppose \(d_p(x)\ge d>0\), choose \(0<\eta\le d/K\) and
let \(\alpha=\mu(N^+(y)\cap F)\in[l,h]\), \(h<1\). Define
\[
 t_*=1-\alpha,\quad t=1-h,\quad c=t+\eta,\quad
 Z_1=N^+(y)\setminus F .
\]
Each vertex of \(F\) sends at least \(\eta\) into \(F\). Its neighbours outside
\(F\) belong to \(\Lambda_{p+1}(x)\) of mass at most \(1-\eta\), a set containing
\(Z_1\). Thus it sends at least \(t_*+\eta\) into \(F\cup Z_1\).
We may assume \(h\ge\eta\) and \(c\le1\).

Starting at \(Z_1\) follow arcs outside \(F\), writing \(Z_i\) for each new
layer. Let \(z_i\) be a lower bound on the cumulative outside mass through
\(Z_i\). Write
\[
 I_i=F\cap\mathcal B_i(y),\qquad i_i=\mu(I_i).
\]
These sets also include vertices reached after an excursion outside \(F\).
A lower bound \(f_i\le i_i\) is obtained by growing balls inside \(F\) with
masses divided by \(\eta\), using initial mass \(\max(1,l/\eta)\) and
multiplying the resulting bounds by \(\eta\). The disjoint sets yield
\(b_i(y)\ge f_i+z_i\). Under \(S(y)<W\) we get
\begin{equation}\label{upperi}
     f_i\le i_i\le u_i=\widehat b_i-z_i .
\end{equation}
An empty interval proves \(S(y)\ge W\).

\paragraph{Initial Estimates.}
Take \(z_1=t\) and use the first exterior step from \eqref{first}
for \(z_2\). With \(A_0=X_p-B_{p-1}\) and \(B_i=0\) for \(i<0\), the full
prefix in subsequent applications of that section has charges
\begin{align*}
 C_F&=B_{p-1}-\gamma B_{p-2}+A_0/c+(1-l)(1/c-1/D),\\
 J_F&=(X_p+1-l)/c-(1-l).
\end{align*}
Here \(C\) is the additional cost in the two layer cuts, while \(J\) is
the additional mass for the order candidate \((z_j+J)/K\). A direct
order candidate \((X_p+z_j)/K\) is available if
\((X_p+z_j+1)/K\le c\). The next lemma reduces both charges.

\begin{lemma}[Replacing the old ball]\label{sub}
Let \(j+2\le k\le n\), \(s=k-j-1\), and put
\[
 e=(u_k-f_{j+1})/s,\quad c_*=c-e,\quad
 R_*=\frac{t+u_k-e}{c_*}.
\]
Use only \(c_*>0\). For \(j\ge2\) one may take
\(C=R_*-t/D\) and \(J=R_*-t\).
For \(j\ge1\) the direct loss \((u_k+z_j)/K\) is available whenever
\((u_k+z_j+1)/K\le c_*\).
\end{lemma}
\begin{proof}
For \(a=j+1,\ldots,k-1\) replace \(F\) by the single first level \(I_a\).
An arc from one of \(Z_1,\ldots,Z_j\) into \(F\) ends in
\(I_{j+1}\subseteq I_a\). Each vertex of \(I_a\) sends at least
\[
 c_a=t_*+\eta-(i_{a+1}-i_a)
\]
into \(I_a\cup Z_1\), since any successor in \(F\) lies in \(I_{a+1}\).
There is no return to the root in this range of distances.

Write \(v=i_{j+1}\ge f_{j+1}\) and \(E=(u_k-v)/s\le e\).
The mean of the \(i_a\) is at most \(u_k-E\) by keeping the first term
and bounding each remaining term by \(u_k\). The mean of \(c_a\) is at
least \(t_*+\eta-E>0\) by telescoping. Thus
\[
 \frac{\sum_a(i_a+t_*)}{\sum_a c_a}
 \le 1+\frac{u_k-\eta}{t_*+\eta-E}
 \le 1+\frac{u_k-\eta}{t+\eta-e}=R_*.
\]
Here \(u_k\ge\eta\). This bounds the ratio of the sums even though
\(v\) is only bounded from below. Some \(a\) has \(c_a>0\) and
\((i_a+t_*)/c_a\le R_*\), since terms with \(c_a\le0\) cannot yield
\(i_a+t_*-R_* c_a\le0\).

Apply the exceptional layer cut of Section~\ref{sec:cut} to the levels
\(I_a,Z_1,\ldots,Z_{j+1}\). The first level costs \(i_a/c_a\), and
the extra cost on \(Z_1\) is at most \(t_*(1/c_a-1/D)\), since its
baseline multiplier is at least \(1/D\). This yields \(C\).
For the order estimate multiply masses of \(I_a\cup Z_1\) by \(1/c_a\),
giving extra cost at most \(R_*-t\). The rows in \(I_a\) then have
outgoing mass at least one into this prefix.

For the direct candidate choose, independently, an \(a\) with
\(i_{a+1}-i_a\le e\). Suppose the proposed growth bound fails and
let \(r'\) be the actual outside prefix mass through \(Z_j\) minus \(z_j\).
Then \(0\le r'<1\) and every exterior row through \(Z_j\) sends more than
\((u_k+z_j)/K+r'\) into the retained prefix. Its total mass is at most
\(u_k+z_j+r'\). The rows in \(I_a\) retain at least \(c_*\), strictly
greater than \((u_k+z_j+r')/K\). This contradicts the order bound.
\end{proof}

\subsection{Two-Step Walks Through the First Levels}
The next observation uses that both of the exceptional levels lie well
below the top when \(j\ge4\). The first level can be the full set \(F\)
collapsed to a single level, or an \(I_a\) from Lemma~\ref{sub}.
\begin{lemma}\label{light}
Write \(E\) for this first level, \(V=E\cup Z_1\) and suppose each vertex
of \(E\) sends at least \(c_0\in(0,1]\) into \(V\). If
\(J\ge\mu(V)/c_0-t_*\) and \(j\ge4\), the two exterior layer cuts are valid
with \(C=J/D\).
\end{lemma}
\begin{proof}
Use the stationary vertices and transfer to hosts of the layer cut in
Section~\ref{sec:cut}. Mark only \(Z_{j-1}\) in rule 1 and no level in rule 2.
Keep the transfers from the retained top level \(Z_j\). Call the levels
through \(Z_{j-3}\) in rule 1 and through \(Z_{j-2}\) in rule 2 light,
including \(E,Z_1\) in both cases. Assign multiplier \(1/(Dc_0)\)
on \(V\) and \(1/D\) on the other light levels. All higher multipliers
remain as in the ordinary cut. This increases the outside cost by
at most \(J/D\) after adding the first level.

Use direct arcs to hosts and two-step walks through light neighbours.
Neither step of the latter can enter a higher marked level, and such
a walk cannot end on top. The same potential (number of marked levels
at or below the starting level) as in Section~\ref{sec:cut} bounds the length of an
expanded cycle by twice its length. All light vertices stay in place.
Rows on the stationary top and on stationary marked levels satisfy
the original estimates. Other rows retain every neighbour needed
below. We check their weighted outgoing masses explicitly.

For a vertex in \(E\), choose outgoing mass \(c_0\) in \(V\), splitting
vertices if necessary. Some neighbour in this selection sends at most
\(c_0/K\) back into the selection. If that neighbour is in \(E\), the union
reached in \(V\) has mass at least \(c_0(2-1/K)\) and suffices. If in \(Z_1\),
its full outgoing mass gives total weight at least
\((1+1-c_0/K)/D\ge1\).

For any other row under consideration, select one unit of neighbours.
Let \(Y\) be its light part of mass \(b\), with \(s'=\mu(Y\cap V)\).
The non-light part contributes at least \(1-b\). If \(b=0\) we are done.
Choose \(v\in Y\) sending at most \(b/K\) into \(Y\).
For \(v\notin E\) we have the usual lower bound
\[
 \frac{1+b-b/K}{D}+(1-1/D)(1-b)\ \ge\ 1.
\]
Indeed all reached contributions are counted with multiplier at least
\(1/D\), with the stated additional weight on the original non-light
neighbours. For \(v\in E\) the mass reached in \(V\) is at least
\(c_0+(s'-b/K)_+\). The weight reached is at least
\[
 \frac{1+(s'-b/K)_+/c_0+b-s'}{D}+1-b
 \ \ge\ \frac{1+b-b/K}{D}+1-b\ \ge\ 1 .
\]
All these estimates count weights at hosts with their transferred
contributions. Applying \(H\) to the auxiliary graph proves the claim.
\end{proof}

For the full prefix use \(J_F\) with \(c_0=c\). For the smaller prefix
use the choice from the ratio estimate in Lemma~\ref{sub}. Each estimate
bounds the same outside mass. Different candidates can use different
first levels.

\subsection{From Local Estimates to a Contradiction}
\paragraph{Bounds Under a Trial Threshold.}
Fix a threshold \(W\) and assume \(S(y)<W\). Start with the full-prefix
estimates and combine inside and outside bounds at each step, using
the maximum with \(B_i\) and with the ordinary growth from \(y\).
Compute \eqref{upperi}, then sweep forward again, this time including
Lemmas~\ref{sub} and \ref{light}. Keep all previous lower bounds and
take maxima of the new ones. If a contradiction occurs, \(S(y)\ge W\).
Otherwise, for the final cumulative lower bounds \(\beta_i\) use
\[
 \min\bigl(W,(\beta_m+\beta_n-(g-1)+U)_+\bigr).
\]
This is valid also when the hypothesis fails. Take the maximum over
the thresholds \(W=U(a/N_w)^2\) rounded down, \(a=N_w,\ldots,1\). We can
stop whenever the next threshold is no larger than the gain already
obtained. No fixed point or limiting argument is required.

\paragraph{Quantiles.}
For each layer \(p\) and trial deficit \(d\), use the quantile bound of
Lemma~\ref{quant} at \(i/N_a\) rounded up, \(0\le i<N_a\). It yields
a mass of at least \(i/N_a\) with \(\alpha\) at most the corresponding
endpoint \(a_i\). Take running maxima of the endpoints, stopping before
the first unavailable endpoint or one. Take \(\eta=d/K\) rounded down.
If \(\eta=0\) use gain zero. Otherwise take the minimum guaranteed gain
over all intervals covering \([\eta,a_i]\), using a running minimum
\(G_i\) through \(a_i\). An empty interval can use \(U\). For a feasible
root the quantile ensures \(\mu\{y\in\Lambda_p(x):S(y)\ge G_i\}\ge i/N_a\).
As \(G_i\) is nonincreasing we obtain
\[
 J_p(d)=\frac1{N_a}\sum_{i\ge1}G_i
 \le\int_{\Lambda_p(x)} S(y)\,\dd\mu(y)
 \quad\text{when }d_p(x)\ge d,\ L(x)>L_0 .
\]
This \(J_p\) denotes an integral bound, distinct from the prefix cost \(J\).

\paragraph{Applying the Common Comparison.}
Use these values of \(J_p(d)\) directly in Lemma~\ref{common}.
For \(g=43\) and \(45\le g\le92\) the single-cutoff test
\eqref{singleline} suffices. For \(g=41,44\) and the remaining
interval calculations set \(P=n-1\), hence \(T=0\), and put
\(w=bK/800\) with a common \(b\in\{1,\ldots,400\}\).
For \(v=i/400\) the endpoint term in \eqref{slice} has coefficient
\((i-b)K/800\). We may choose \(i\) separately on each interval.
The next two paragraphs describe the calculation for \(41,43,\ldots,92\).

\paragraph{Ball Profiles.}
The first program, \texttt{profiles.cpp}, replays the passes in Section~\ref{sec:testing}
through girth 92, keeping the certified order bound, joint bound and
individual cumulative bounds at each girth from 8 to 92.
It rounds these down to multiples of \(10^{-7}\) before checking another
53 passes in \texttt{targets.txt}. Each row gives the girth, number of
rank subdivisions and proposed ball bounds at radii \(3,\ldots,n\).
For each proposal, the ordinary step or the full rectangle test of
Section~\ref{sec:testing} is required to succeed. In these extra passes the
first-return test in Lemma~\ref{return} tries starting masses
\(\lfloor b i/32\rfloor_{\rm grid}\), \(1\le i<32\). Here \(b\) is the
scaled target mass and \(d\) is the interior degree parameter of that
estimate. For starting mass \(u\), begin with \(u/d\) rounded down and
iterate ordinary growth. If the bound through level \(h+1\), multiplied
by \(d\), exceeds \(b\), the mass returning by time \(h\) is at least \(b-u\).
This is exactly the set argument of Lemma~\ref{return} with a finite list
of choices. Internal arithmetic in this stage uses units of \(10^{-9}\).

\paragraph{Final Inequalities.}
The second program, \texttt{gain.cpp}, combines the profiles with the
ordinary initialization in Section~\ref{sec:cut}. It uses units of \(10^{-7}\),
takes maxima of valid order bounds and propagates lower bounds on balls
through \(g-1\). Each row of \texttt{jobs.txt} specifies
\((g,N_a,N_d,100L_0,N_w,\text{passes},\text{mesh},\text{reach})\).
The mesh parameter gives a maximum interval length of its reciprocal
for \(\alpha\). In Lemma~\ref{sub} use \(k\le\min(n,j+\text{reach})\).
The separate file \texttt{bands.txt} omits \(100L_0\) and appends
all cutoffs in hundredths. The script \texttt{slices.py} verifies
\eqref{slice} by integer arithmetic.

All upper costs are rounded up and guaranteed gains down. In
Lemma~\ref{sub}, the code rounds \(e\) up when subtracting it from \(c\)
and down when subtracting it from \(u_k\). Floating-point choices
of a deletion mass are subjected to integer tests before use.
Products for fixed-point division and multiplication use widened
integers. The code checks strict inequalities at the given parameters.
It does not verify the graph-theoretic lemmas by machine.

These comparisons prove the required strict inequality for \(41\)
and \(43\le g\le92\). For the remaining rows we use more information
about the first few distances at the same root.
\section{Preserving an Early Gain}\label{sec:refine}
We describe refinements in a form that works for all the remaining
finite rows. Each is an additional valid candidate for a lower bound.
This allows the algorithm to use different subsets of the candidates
without separate graph-theoretic arguments.

\subsection{A Second Deletion and Earlier Returns}
For the ranks in \eqref{rank} write
\(e=B_{j-1}-B_{j-2}\) and
\[
 W=\max\{g/2-B_{j-2}, H-B_{j-2}+\gamma B_{j-3}\}.
\]
For a listed mass \(f<1\) at level \(j\ge2\), choose
\(0\le q'\le a-f\) with
\[
 q'<1-f,\qquad s=W-e/(1-f-q')>1,\qquad
 d'=(a-f-q')/s<1-f-q'.
\]
A further loss candidate is \(q'/K+d'\), and the corresponding
quantile upper bound in Lemma~\ref{quant} is \(f+q'/K+d'\).

Indeed after the listed vertices are deleted, suppose every remaining
top vertex sends more than \(q'/K+d'\) into the remaining prefix.
If the top mass exceeds \(q'\), delete \(q'\) more by Lemma~\ref{del}.
The preceding level retains at least \(1-f-q'\) and the top retains
more than \(d'\). Taking \(\rho>d'\) up to both retained requirements,
\eqref{harm} or Lemma~\ref{cut} gives
\(W\le e/(1-f-q')+(a-f-q')/\rho<W\).
If the original top mass \(\lambda\) is at most \(f+q'\), delete it all.
The extra mass of the penultimate level over the nominal \(e\) costs
at most \((a-\lambda)/(1-\lambda)\). Thus
\(W\le(e+a-\lambda)/(1-\lambda)\), impossible since
\(W(1-f-q')>e+a-f-q'\) and \(W>1\).
At actual rank \(f'<f\) replace \(q'\) by \(q'+f-f'\).
The denominators stay fixed. The rank plus the loss changes by
\(-(1-1/K)(f-f')\), so the guaranteed coverage does not decrease.
Deleting the mass \(f'<f\) of all vertices below the claimed quantile
similarly gives the quantile assertion.

Let \(Y_h\) now denote the set of targets with no first return by
time \(h\) and \(s_h=\hat\mu(Y_h)\). When \(s_h>0\), for
\(1\le j\le h,\ 0\le u\le s_h/d\), start \(\beta_1=u\) and apply
\(j\) ordinary steps \(O_g\). Then
\[
            s_{h-j}\ge d\max\{B_j,\beta_{j+1}\}.
\]
In fact the expansion of \(Y_h\) by \(i\) steps stays in \(Y_{h-i}\).
Divide masses by \(d\) and apply the set argument of Lemma~\ref{return},
as well as the single-root bound from any member of \(Y_h\).
A right side greater than \(b-A_{h-j}\) proves \(A_h\ge b-du\).
The calculation tries \(u\) on a grid of step \(1/200\) and only
uses rejected values. The list depth and the strip width can both
be increased to ten subject to the stated distance restrictions.

\subsection{Conditional Bounds at Several Radii}
Suppose the local rectangle argument, changing only the prefix
bounds at the current root, has established
\[
      (\forall j\in J,\ b_j\ge a_j)\ \Longrightarrow\ b_i\ge v,
           \qquad \varnothing\ne J\subseteq\{1,\ldots,i-1\}.
\]
For arbitrary presently known lower bounds \(\beta_j\) we may use
\begin{equation}\label{shift}
          b_i\ge v-\max_{j\in J}(a_j-\beta_j)_+ .
\end{equation}
Increase the mass at one first neighbour by the maximum on the right.
Every ball in question gains that same amount, the distances are
unchanged and no outgoing mass decreases. Apply the implication and
deduct the increase. For a sum of two balls deduct twice the increase.
This is why a table of finitely many shifts suffices between grid points.

In particular the tables use one, two or three consecutive preceding
radii with \(a_j=B_j+s,\ s=z/25,\ 1\le z\le10\), and also different
shifts at different radii. All changes are confined to the current root.
Every estimate used at a different starting point retains the unconditional
table. This applies also inside a normalized induced subgraph.
For a set of initial mass \(s\ge1\), add a source with just this set as
out-neighbours. Write \(G_j(s)\) for a certified lower bound on the mass
reached from the set in zero through \(j-1\) steps. This is the same
rectangle calculation with first ball \(s\). When a target exceeds
\(g/2\) but is smaller than \(K\), omit the harmonic coverage term
requiring \(x\le g/2\). An empty intermediate layer would close a
prefix of mass less than \(K\), which is impossible.
For \(b_p\ge x\ge1,\ p+j-1<g\), we have
\begin{equation}\label{setgrow}
               b_{p+j-1}\ge G_j(s)-(s-x)_+ .
\end{equation}
Take a subset of mass \(s\) by splitting, or increase one mass to
make up the shortfall and subtract the increase afterwards.

\subsection{Improving the Exterior Estimate}
The deletion bound \eqref{dil} also holds with
\(s=g/2-J-\beta_{j-2}\), where \(J=0\) ordinarily. Apply
\eqref{harm} to the retained prefix in place of the layer cut in
\eqref{delcost}. The last denominators are at least \(1-f\) and
\(\delta-f/K\), and the same overshoot argument applies. For an
exceptional set \(E\) retaining mass at least \(c_0\) into \(E\cup Z_1\)
the surcharge is at most
\(\mu(E)/c_0\le(\mu(E)+t_*)/c_0-t_*\le J\).
Use the full or reduced prefix from Lemma~\ref{sub}.
The first exterior step similarly allows \(g/2-B_{p-1}\)
in place of \(H-W\) in \eqref{first}. In each nonempty \(I_j\) some vertex sends at most
\(i_j/K\) within \(I_j\), and all its other internal successors lie in
\(I_{j+1}\). Thus \(i_{j+1}\ge\max\{i_j,(1-1/K)i_j+\eta\}\).
We may lower \(u_j\) to
\(\min\{u_j,u_{j+1},K(u_{j+1}-\eta)/(K-1)\}\).

For the first step with a reduced prefix choose \(3\le k\le n\) and
\(0<c_*\le c-(u_k-f_2)/(k-2)\). Some \(2\le a<k\) has
\(i_{a+1}-i_a\le c-c_*\). Put \(u=u_k\), or \(u=u_2\) when \(k=3\).
Writing \(r'=t_*-t\), \(I_a\) sends at least \(c_*+r'\) into
\(I_a\cup Z_1\). Every arc from \(Z_1\) into \(F\) lands in \(I_2\).
Therefore \(z_2\ge t+1-\ell\) with either of the following losses.
\begin{align*}
 \ell&=(u+t)/K \quad\text{if } (u+t)/K<c_*,\\
 \ell&=(c_*-v)/K+(t-c_*+v)/s,\qquad
 s=g/2-u/v>1,\quad 0<v\le c_*,\quad c_*-v\le t .
\end{align*}
Failure of the first gives outgoing mass greater than \(\ell+r'\)
in a prefix of mass at most \(u+t+r'\). For the second, delete
\(c_*-v+r'\) from \(Z_1\) by Lemma~\ref{del}. The retained requirements
are at least \(v\) on \(I_a\) and strictly greater than
\((t-c_*+v)/s\) on the remaining top. Even if the top disappears
the reciprocal sum is strictly below \(g/2\).

\subsection{Expansion from a Set Seen by Both Roots}
Let \(O_i=\BB_i(y)\setminus F\) count all exterior endpoints,
including paths that re-enter \(F\). Write
\(T=\Lambda_{p+1}(x)\), \(D'=(T\cap O_2)\setminus O_1\) and
\(h'=1-\mu(D')\). Then
\begin{equation}\label{retentionh}
 t_*+\eta\le h'\le\min(1,1-2\alpha+i_2+\alpha/K).
\end{equation}
The first bound uses \(O_1\subseteq T\). For the second, a point
of \(I_1\) sends at most \(\alpha/K\) to \(I_1\), so it sends at most
\(i_2-\alpha+\alpha/K\) into \(F\). All its other successors are in
\(O_1\cup D'\).

\begin{lemma}\label{retain}
Let \(2\le k<n,\ X=i_k+t_*\), and \(s\ge1\).
If \(i_{k+1}-i_k\le t_*+\eta-h'X/s\), then
\[
 b_j(y)\ge i_{\min(j,k)}+t_*+G_j(s)-s\qquad(1\le j\le n).
\]
Otherwise \(i_{k+1}>\eta+(1-h'/s)X\).
\end{lemma}
\begin{proof}
Write \(u=i_{k+1}-i_k\), \(V=I_k\cup O_1\).
Under the hypothesis \(X\le s\) by \eqref{retentionh}.
Multiply masses on \(V\) by \(s/X\), and at vertices of \(I_k\)
retain only arcs to \(V\cup D'\). Originally each such vertex sends
at least \(t_*+\eta-u\) into \(V\), and at least
\(t_*+\eta-u+\mu(D')\) into \(V\cup D'\).
For clarity, let \(a_V,a_D\) denote the two outgoing masses into
\(V,D'\), respectively. The two preceding estimates give
\[
 (s/X)a_V+a_D=(a_V+a_D)+(s/X-1)a_V
 \ge(s/X)(t_*+\eta-u)+\mu(D')\ge1.
\]
This uses the total mass of \(D'\) only in a bound for the union.
Individual vertices need not send arcs to all of \(D'\).
Every endpoint outside \(V\) reached in at most \(j-1\) steps from \(V\)
is in the original \(j\)-ball of \(y\). Indeed a walk avoiding \(I_k\)
starts at \(O_1\). Otherwise after its last visit to \(I_k\) it steps
into \(O_1\) or \(D'\), which cost one or two steps from \(y\).
This step has already used one of the \(j-1\) available steps.
The outside mass is at least \(G_j(s)-s\), disjoint from
\(I_{\min(j,k)}\cup O_1\). The alternative is rearrangement.
\end{proof}

For example, for \(g=35\) the tables give \(B_{17}=16.4297139\) and
\(G_{17}(1.6)=16.9862339\). The lemma retains all but \(0.0434800\)
of \(i_k-\alpha\) above \(B_{17}\) in the first case. In a threshold
test use \(x_0=f_k+t\) and \(h^*=\min(1,1-2l+u_2+l/K)\). If
\(x_0+G_n(s)-s\) reaches a rejected endpoint for \(b_n\), or
\(2x_0+G_m(s)+G_n(s)-2s\ge g-1-U+W\), the first case is impossible.
We can raise \(f_{k+1}\) to at least \(\eta+x_0(1-h^*/s)\).

\subsection{Combining Slopes}
For \(D_p=\sum_{i\le p}\omega_i d_i\) we have
\(D_{p-1}\ge R_p=K(p-X_p)_+\), since the previous weights are one.
Starting at \(\mathcal C_0(v)=0\), use
\[
 \mathcal C_p(v)=c_p(v;L_0)+
      \min_{w\ge v}\{\mathcal C_{p-1}(w)-(w-v)R_p\}.
\]
The sum of the first \(p\) integrals is at least
\(vD_p-\mathcal C_p(v)\), by writing the previous lower bound at slope
\(w\) as \(vD_{p-1}+(w-v)D_{p-1}-\mathcal C_{p-1}(w)\).
This gives \eqref{slice} with \(\mathcal C_{n-1}\) in place of \(C\).
Using the ordinary sum of costs is the special choice \(w=v\).
The sliced comparisons with the conditional bounds prove the assertion
for \(37,38,39,40,42\). The set estimates and combined slopes give
\(33,35,36\) by the same comparison.
\section{A Weighted Comparison for the Remaining Rows}\label{sec:joint}
It remains to treat \(26\le g\le32\) and \(g=34\).
A single inequality covers these eight cases. It distinguishes the
size of the gain at the second root and also restricts how frequently
different roots can use the same set of endpoints. We give the averaging
argument before the refinements of the local calculations.

\subsection{Counting Crossings of a Level Set}
Put \(P=n-1,\ Q=M-B_{g-1-P},\ B_*=g-1-U\).
Let \(H\) now be a nonnegative nondecreasing continuous piecewise affine
function with \(H(0)=0\), constant from \(U\) onwards. Define
\begin{align*}
 R_t&=\{y:S(y)\ge t\},&
 Y_H(x)&=\int_{F_P(x)}H(S(y))\,\dd\mu(y),\\
 A_t(x)&=\ind_{x\notin R_t}\mu(F_P(x)\cap R_t),&
 C_{t,z}(x)&=\tfrac12\big[Mz^2+\ind_{x\in R_t}\{M(1-2z)+L(x)-1\}\big].
\end{align*}
The choice of \(H\) and the nonnegative weights \(\kappa_{t,z}\)
may depend on \(g\). Each \(t>0,\ 0\le z\le1\).

\begin{lemma}\label{joint}
In a counterexample it is impossible to have, for every \(x\) and
some fixed \(\epsilon>0\),
\begin{equation}\label{jointineq}
 Y_H(x)+\sum_{t,z}\kappa_{t,z}A_t(x)
 \ge Q H(S(x))+\sum_{t,z}\kappa_{t,z} C_{t,z}(x)+L(x)-1+\epsilon .
\end{equation}
One can replace \(Q\) on the right by any upper bound \(Q(x)\) on the
mass of the positive in-ball of radius \(P\) at \(x\).
\end{lemma}
\begin{proof}
In Lemma~\ref{unified} take \(p_0=P\le m\), \(I(x)=Q(x)\),
\(\rho=1\), and \(\Phi(u)=H(U-1+u)\). Indeed \(u(x)=1-L(x)\)
and \(U-1+u(x)=S(x)\ge0\). Use the sets \(R_t\) with their
indicated weights. The root supplied by \eqref{oneprinciple} violates
\eqref{jointineq} even for \(\epsilon=0\).
\end{proof}

\paragraph{Two Preliminary Bounds.}
The same test also gives useful information when its margin is
negative. Suppose that the comparison \eqref{jointineq} has been
verified with \(\epsilon=-e<0\) under the assumption \(T_0\le M\),
using ordinary order bounds. Then \(M-e\) is an order bound.
Indeed, if \(T_0\le M-e\), the strict diagonal term in \eqref{pair}
gives \(\E(L-1)>M-T_0\ge e\). The expectation of the right side
of \eqref{jointineq} therefore strictly exceeds that of the left
by the two counts in Lemma~\ref{unified}. For this application start
with an unweighted graph and keep exactly \(r\) outgoing arcs per vertex.
The resulting order bound extends to positive masses by splitting.

The first passes at \(29,30\) give respective margins at least
\(-.019254702,-.051284995\). Thus they allow \(K=26.98,27.948\),
respectively, when recomputing local bounds for the final passes.
In particular neither final pass supplies an input to itself.

\subsection{Integrating the Rank Tables}
Partition the possible values of \(L\) at all breaks of \(H(U-L)\)
and of the indicators. On an interval \((l,h]\) put \(s_0=U-h\).
Then \(S(x)<t\) is equivalent to \(s_0<t\). In loss interval \(j\)
of layer \(p\) let \(G_i\) be nonincreasing positive lower bounds
guaranteeing mass at least \(\rho_i\) with \(S(y)\ge G_i\), where
\(0=\rho_0<\rho_1<\cdots\). Missing entries give zero. The layer's
contribution on the left of \eqref{jointineq} is at least
\begin{equation}\label{Jtable}
 J_{pj}=\sum_i(\rho_i-\rho_{i-1})
 \left(H(G_i)+\sum_{s_0<t\le G_i}\kappa_{t,z}\right).
\end{equation}
Indeed the integrand is nondecreasing in \(S(y)\) for this fixed
source interval. For several tables use the union of their partitions.
Round a rank to the next available higher rank, a required loss to
the previous lower loss, and a required source cutoff down. Take the
largest applicable lower bound at each rank. Each rank interval is
counted just once. In the initial intervals one can use nonnegativity,
and for \(L\le0\) the largest required value is at \(L=0\).

\paragraph{Linear Comparison.}
Put \(\beta_1=1\) and
\[
 \beta_{p+1}=\max(B_{p+1},\beta_p+1-d_p/K),\qquad
 h_p=K(\beta_p+1-\beta_{p+1}).
\]
The increments of the input table lie in \([0,1]\). Inductively this
also holds for \(\beta\), with \(\beta_p\le b_p\), by using both the
ordinary cap and the actual layer. Thus \(0\le h_p\le d_p\), and a
rank estimate at the lower endpoint of the bin containing \(h_p\)
is available. Telescoping gives
\[
 \sum_{p=1}^P\omega_p h_p\ge KL/2,\qquad
 K(p-X_p)_+\le\sum_{i<p}h_i\le K(p-B_p)\qquad(2\le p\le P).
\]
With nonnegative slopes \(v_p\), let \(c'_p\) be the maximum of zero
and \(v_p\omega_p b-J_{pj}\) over all loss bins with right endpoint \(b\).
Summation by parts now bounds the left of \eqref{jointineq} below by
\begin{equation}\label{bilinear}
 v_P KL/2-\sum_p c'_p+
 \sum_{p=2}^P(v_{p-1}-v_p)
 \begin{cases}
 K(p-X_p)_+&v_{p-1}\ge v_p,\\
 K(p-B_p)&v_{p-1}<v_p .
 \end{cases}
\end{equation}
Only the last weight can differ from one. This formula also permits an
increase of slope, charging the upper prefix loss at such a change.
Both sides are affine on the chosen interval. It suffices to check its
endpoints with the one-sided value at the open end.

For \(g=29\) the comparison also uses an endpoint-dependent \(Q(x)\).
Here \(m=n=14\), so \(b_{14}\ge(B_*+s_0)/2\).
Use this as the last entry in \eqref{dil} to bound \(b_{15}\)
from below, keeping the preceding certified entries. Subtract the result
from \(M\) to bound the in-ball at radius \(13\). All endpoints in a
single interval use the same \(s_0\). For \(g=34\) the sum of crossing
terms is empty. The other linear comparisons use the same formula.

\paragraph{Keeping the Last Two Increments.}
The rows \(26,28\) keep two additional integers in the comparison.
Let \(D_0=KW_0\) and take \((W_0,Z_0)=(1100,211)\) or \((800,125)\),
respectively. At step \(p\), a state \((d,a,b)\) of a shortest-path
calculation certifies
\[
 b_i\ge\beta_i(d)=\max\{B_i,i-d/D_0\}\quad(1\le i\le p),\qquad
 d\ge\lfloor D_0(p-X_p)_+\rfloor .
\]
Its cost lower-bounds the cumulative contribution in \eqref{Jtable}.
Define the stored excess by
\[
 e_p(d)=\min\{\lfloor .4Z_0\rfloor,
 \lfloor Z_0(\beta_p(d)-B_p)\rfloor\}.
\]
At \(g=28\), \(a,b\) give lower bounds in units \(1/Z_0\) for the
common excess at the last two and three radii. At \(g=26\) they give
the separate excesses at \(p-1,p-2\). Start at \((0,0,0)\) and
ignore unavailable history.

Compute a lower bound \(q\) for \(b_{p+1}\) by ordinary growth and
\eqref{shift}. Use \(\beta_i(d)\) and also the stored excesses for
the one-, two- and three-radius conditions. For \(26\) the unequal
conditions use the three excesses \(e_p(d),a,b\), divided by \(Z_0\).
Each candidate gives an upper bound \(\lceil D_0(p+1-q)\rceil\)
for the next loss index. Take their minimum \(G\), allowing the part
depending only on \(d\) to be increased to its running maximum in \(d\).
For a loss bin with upper endpoint \(C_p\rho\) use
\[
 d'=\min\{G,d+\lceil W_0 C_p\rho\rceil\}.
\]
Add \(J_{pj}\) to the cost. At \(28\) use
\(a'=\min(e_{p+1}(d'),e_p(d)),\ b'=\min(a',a)\).
At \(26\) use \((a',b')=(e_p(d),a)\).
The upper bounds for the new loss respect
\(d'\ge\min\{d,D_0(p-B_p)\}\), since the growth candidates used
are at most \(\beta_p(d)+1\). The unequal-window test enforces this
bound separately. If \(d'<d\), all earlier bounds were already
supplied by \(B_i\), since \(i-B_i\) is nondecreasing. Thus the
invariant on the entire prefix is preserved.

For identical states retain the least cost. A state with no smaller
\(d\), no larger \(a,b\) and no greater cost can replace another one.
For the same bin the formula for \(d'\) is nondecreasing in \(d\)
and nonincreasing in the stored excesses. Indeed the ordinary part
is replaced by its running maximum and each conditional estimate
subtracts only positive shortfalls. Also \(e_p(d)\) is nonincreasing.
The replacing state thus has no smaller next loss index and no
larger new excesses. Increasing the loss index preserves
the prefix feasibility test. Equal-cost consecutive bins can retain
the last bin, and once the cap \(G\) is attained there is no advantage
to a higher cost for the same state. These reductions may all be
omitted. On the final step \(D_0 L\le d+d'\).
Discard a path only if this excludes \(L>l\), and otherwise maximize
the required affine value at \(l\) and \(\min(h,(d+d')/D_0)\).
Every actual root is represented by a path or by one with weaker
constraints and no higher cost.

\subsection{Why the Local Order Bound Is Available}
When using \(K=M\) in a minimal example, the preceding computation
only needs the subset property. Every ordinary ball omits its root.
In the second-root argument \(p+j\le g-1\), so \(F\cup F_j(y)\)
omits \(x\). If required, an artificial source can reproduce the original
first step and boundary vertices can be sent to a new disjoint directed
cycle of length at least \(g\). On every reweighted subset take a terminal
strongly connected component. It is contained in the old proper subset,
is a singleton with no internal arc, or is a new cycle on which some row
sends at most a \(1/g\) fraction of the cycle mass. Thus the subset
property survives this completion. Shortcuts reducing the girth use
the already certified order bound at that smaller girth. In particular,
the procedure never invokes \(M\) as a proved order bound on the whole
counterexample.

\subsection{Choosing a Witness for a Rank}
We explain how the stronger rank estimates used in \eqref{Jtable}
are certified. Fix a layer and a rank \(q_0\), and suppose that mass
less than \(q_0\) in the layer attains the proposed positive gain.
Call this exceptional set \(W_0\). Among the other vertices choose
\(y\) minimizing \(\alpha=\mu(\out(y)\cap F)\). Lemma~\ref{quant} and
the second deletion give an upper bound on this minimum. We cover its
possible values by intervals \([a,a']\subseteq[\eta,1)\).
On each interval write \(t=1-a'\) and \(t_*=1-\alpha\).
Every point
of \(F\setminus W_0\) sends at least \(a\) into \(F\). We still use
\(\eta\) for the unconditional minimum within \(F\).

For internal expansion only, the minimum may be raised to
\(e=\max(\eta,a-q_0)\), starting at first mass \(a\).
Indeed if \(e>\eta\), delete \(W_0\), then restore the outgoing mass
lost by \(y\) by adding it to a retained neighbour of \(y\). There is
one since \(a-q_0>0\). All retained rows send at least \(e\) into
the remaining graph. Apply ordinary growth after dividing by \(e\).
When the added mass is removed, the original first neighbours in \(W_0\)
replace it in every ball. This stronger internal estimate is a statement
about the witness for the rank. The other vertices in its interval
need not satisfy it. An estimate valid for a larger deletion allowance
is valid for every smaller allowance.

\subsection{Charging Each Exceptional Vertex at Its First Visit}
Write \(c_1=1-1/K\), \(\delta_j=i_{j+1}-i_j\),
\(w_j=\mu(W_0\cap(I_j\setminus I_{j-1}))\) and
\(w_{\le j}=\sum_{l\le j}w_l\). The sets \(I_j\) count paths even
when they have left \(F\) and come back. Put
\(r_j=(\eta-u_j/K)_+\), \(h_0=a-\eta\). We have
\begin{align}
 \delta_j&\ge r_j,&
 c_1 w_j&\ge
   \left[\min\{\eta-i_j/K,\ a+c_1i_j-i_{j+1}\}\right]_+ ,
 \label{arrive}\\
 i_{j+1}&\ge c_1 i_j+a-c_1 w_{\le j},&
 i_j&\ge a+(B_j-1)(a-w_{\le j})_+ .\label{arriveall}
\end{align}
For \eqref{arrive}, first apply the order bound in \(I_j\). Next delete
only the exceptional vertices first reached at \(j\). Before deletion
the old points send at least \(\eta\) to \(I_j\) and the remaining
new points at least \(a-\delta_j\). They lose at most \(w_j\).
Applying the order bound to what remains proves the inequality, also
valid if all were deleted since then \(w_j=i_j\ge a\).
Deleting all exceptional points in \(I_j\) proves the first inequality
of \eqref{arriveall} in the same way. For the second, if \(w_{\le j}<a\),
expand from \(y\) in \(F\setminus W_0\) with outgoing requirement
\(a-w_{\le j}\) through radius \(j\), then add back \(w_{\le j}\).
Otherwise \(i_j\ge\alpha\) suffices.

For \(0\le\theta\le1\) put
\(d_j(\theta)=\min(r_j,\theta h_0)+\theta r_j\).
Then \(c_1w_j\ge d_j(\theta)-\theta\delta_j\). Indeed,
when \(r_j>0\), put \(v=\delta_j-r_j\ge0\) in \eqref{arrive}
and use \(\max(0,\min(r_j,h_0-v))\ge\min(r_j,\theta h_0)-\theta v\).
Thus \(c_1\sum_{s=j}^{l-1}w_s\) is at least
\(\sum_{s=j}^{l-1}d_s(\theta)-\theta(u_l-f_j)\).
For a backwards update define
\[
 E_{j+1}(\theta)=\max_{j+1<l\le n}
       \left(\sum_{s=j+1}^{l-1}d_s(\theta)-\theta u_l\right).
\]
Use this maximum only when \(j+1<n\), and otherwise use the
trivial lower bound zero for future cost. In the nonempty case the
future cost is at least \(E_{j+1}(\theta)+\theta i_{j+1}\).
Since the whole cost is at most \(c_1q_0\), \eqref{arriveall} gives
\[
 c_1i_j\le(1-\theta)u_{j+1}+c_1q_0-a-E_{j+1}(\theta).
\]
In addition, \eqref{arriveall} implies
\(w_{\le j}\ge(a-(u_j-a)/(B_j-1))_+\) for \(B_j>1\).
These estimates reserve disjoint parts of the allowance for early
and late first visits.

There is a discrete improvement even for real masses. For \(l<e\)
put \(R=\sum_{l\le j<e}r_j\), let \(R_k\) sum the largest \(k\)
of these terms, \(R_0=0\), and put \(\sigma'=u_e-f_l-R\).
If \(\sigma'<0\) the interval is infeasible. Otherwise
\begin{equation}\label{integerlayers}
 B=c_1\sum_{l\le j<e}w_j
 \ge R-\max_{0\le k\le e-l}\{R_k-(kh_0-\sigma')_+\}.
\end{equation}
If \(B\le A'<R\), let \(k_0\) be the least integer with
\(R_{k_0}\ge R-A'\). Then
\(i_e-i_l\ge R+k_0 h_0-A'\).
Indeed let \(J=\{j:c_1w_j<r_j,\ l\le j<e\}\) and \(k=|J|\).
On \(J\), \eqref{arrive} forces \(\delta_j\ge h_0+r_j-c_1w_j\),
and elsewhere \(\delta_j\ge r_j\). Therefore
\[
 R-B\le\sum_{j\in J}(r_j-c_1 w_j)
 \le\min\{R_k,\ i_e-i_l-R-kh_0+R_k\}.
\]
These are the two claims. Use suffix maxima for \(r_j\) if necessary,
since \(i_j\) is nondecreasing. Bounds on disjoint intervals may be
added. Overlapping alternatives are combined by a maximum.
In particular, if \(P_{l-1}\) and \(D_e\) bound the costs before \(l\)
and from \(e\) on, take \(A'=c_1q_0-P_{l-1}-D_e\).
Using \(a+c_1i_{l-1}-i_l\) as an additional lower bound
on the actual preceding cost gives, for \(l>1\),
\(i_e\ge R+k_0h_0-c_1q_0+D_e+a+c_1f_{l-1}\).
Here \(k_0\) retains the value obtained from the first allowance.

\subsection{Shared Exits and the Exterior}
Use \(O_i=F_i(y)\setminus F\), \(o_i=\mu(O_i)\) and now take
\(Z_i=O_i\setminus O_{i-1}\). The earlier pure exterior lower bounds
remain valid. Every successor of \(Z_i\) lies in \(F\cup O_{i+1}\)
and any successor in \(F\) belongs to \(I_{i+1}\). These are the layer
conditions used by the cuts, even if a shortest path re-enters \(F\).
Let \(T=\Lambda_{p+1}(x)\), \(\tau=1-\eta\),
\(C_j=T\cap O_j\), and \(e_j=\tau-\mu(C_j)\).
Then \(e_1=\alpha-\eta\), and \(e_j\) is nonincreasing.
For \(s<j\), pick a vertex of \(I_s\) sending at most \(i_s/K\)
back into \(I_s\). Its exterior successors all lie in \(C_j\), so
\[
                i_{s+1}\ge c_1 i_s+\eta+e_j .
\]
With \(A_1=a,D_1=0,\ A_{j+1}=c_1 A_j+\eta,\ D_{j+1}=c_1D_j+1\),
this gives \(e_1\le\nu_1=a'-\eta\) and \(e_j\le\nu_j\), where
\[
 \nu_j=\min\{\nu_{j-1},(u_j-A_j)/D_j,\ u_j-c_1 f_{j-1}-\eta\}.
\]
An additional upper bound is
\[
 \left(\frac{u_j-a}{j-1}+\frac{u_j-j(\eta-u_j/K)_+/2}{K}-\eta\right)_+ .
\]
Indeed \(i_s\le u_j-(j-s)(\eta-u_j/K)_+\). Average the preceding
one-step inequality over \(1\le s<j\).

For \(a_0\le j,\ j+2\le k\le n\), let
\(e=(u_k-f_{j+1})/(k-j-1)\), \(c_*=1-\nu_{a_0}-e>0\).
At index \(j+1\le q<k\) the set \(I_q\) sends at least
\(c_q=1-\nu_{a_0}-(i_{q+1}-i_q)\) into \(V=I_q\cup C_{a_0}\).
Some \(q\) has \(c_q\ge c_*\). For another choice with \(c_q>0\)
we have
\begin{equation}\label{sharedratio}
 \frac{i_q+\tau}{c_q}\le B=\frac{u_k-e+\tau}{c_*}.
\end{equation}
To see this put \(d'=(u_k-i_{j+1})/(k-j-1)\le e\). Average the
numerators and denominators, obtaining at most \(u_k-d'+\tau\)
and at least \(1-\nu_{a_0}-d'\), respectively. Their ratio bound
is nondecreasing in \(d'\), since \(u_k\ge\eta\).
Cross multiplication proves the claim, with nonpositive denominators
unable to witness it. The same reasoning bounds \(i_q/c_q\) by the
larger of \(u_k/(1-\nu_{a_0})\) and \((u_k-e)/c_*\).

Consequently the extra order cost of scaling \(V\) by \(1/c_q\)
is at most \(J=B-\tau\). The reciprocal cost is at most \(J\)
for \(a_0\le j-1\), since deletion leaves the exits intact.
The two-step cost is at most \(J/D\) for \(a_0\le j-3\).
For the last assertion use Lemma~\ref{light} with \(E=I_q\),
and \(C_{a_0}\) in place of \(Z_1\) in the scaled set. A step from
\(E\) ends no later than \(Z_{j-3}\), so the proof of the length bound
and both lower estimates for the transferred mass are unchanged.
The same arguments allow \(E=F\) with \(X_p\) as mass bound and
\(1-\nu_{a_0}\) as retained requirement, without the increment cost.

For \(a_0=j\) put \(\Delta=1+o_j-o_{j+1}\). If \(\Delta\le0\)
the next layer already has mass at least one. Suppose \(\Delta>0\)
and \(c_q>0\). Multiplying masses
on \(V\) by \(\max(1,\Delta/c_q)\) gives minimum outgoing mass
\(\Delta\) in \(I_q\cup O_j\). Thus
\begin{equation}\label{sharedcut}
 K\Delta\le\max\{o_j+i_q,\ o_j-\tau+(i_q+\tau)\Delta/c_q\}.
\end{equation}
For \(B<K-1,\ z_j>\tau\), \eqref{sharedratio} gives
\[
 o_{j+1}\ge z_j+1-\max\{(z_j+u_k)/K,(z_j-\tau)/(K-B)\}.
\]
Both loss slopes are at most one. If \(\Delta\ge\ell+o_j-z_j\)
with \(\ell>0,\ d=K\ell-z_j>0\) and \(i_q<d\), the first term
of \eqref{sharedcut} is insufficient. Hence
\[
 i_{q+1}\ge (1-\rho)i_q+1-\nu_j-\rho\tau,\qquad
 \rho=\max\{\ell/(d+\tau),1/(K-1)\}.
\]
Indeed \(K\Delta-o_j+\tau\ge d+\tau+(K-1)(\Delta-\ell)\).
If \(c_q\le0\) the increment bound is immediate. Use
\(\ell=1+z_j-\widehat b_{j+1}+f_{j+1}\), or strengthen it under a trial
lower bound on \(i_{j+1}\) or upper bound on \(o_{j+1}\). Only the
failure of such a trial gives a new bound in the opposite direction.

\subsection{Using a Terminal Bound Backwards}
Under \(S(y)<W\), put \(D'_j(s)=G_j(s)-s\).
Lemma~\ref{retain} at \(k\) cannot take its first alternative once
\[
 i_k+t\ge T_s=\min\{\widehat b_n-D'_n(s),
 (B_*+W-D'_m(s)-D'_n(s))/2\}.
\]
The endpoint \(\widehat b_n\) here must be strict. Either it
was rejected by the prefix test, or it is \(M\). In the latter case
the ball omits the root, which has positive mass, and \(T_0\le M\).
The other endpoint is strict by \(S(y)<W\).
For \(s>h^*\) this gives
\[
 i_k\le\max\{T_s,\ s(u_{k+1}-\eta)/(s-h^*)\}-t .
\]
The maximum allows for \(i_k+t<T_s\).

For a forward update let \(x_0=f_k+t\ge T_s\). One can also use
\(s'=s+x_0-T_s\) in Lemma~\ref{retain}. Indeed, by splitting vertices
we may select mass \(s\) from a starting set of mass \(s'\). Thus
\(G_j(s)\) still bounds the total mass reached from the larger set.
Its gain over the starting mass is at least \(D'_j(s)-(s'-s)\).
The new threshold is therefore at most \(T_s+s'-s=x_0\), so the
first alternative is still impossible. This step uses no interpolation
between entries of the table.

With either admissible starting mass, denoted again by \(s\), take \(\ell\ge(f_k+t)/s\) and
\(h_1=1-2a+a/K\). In the second alternative we have
\(i_{k+1}\ge f_k+t+\eta-\ell(h_1+i_2)\).
For \(e_0\le K\eta,\ 1\le v\le1+(k-1)/(K-1)\), if \(i_{k+1}<e_0\)
then inverse ordinary growth gives
\(i_2\le e_0-v(e_0-i_{k+1})\) by Bernoulli's inequality. Thus we may
also use
\[
 i_{k+1}\ge\min\{e_0,
 (f_k+t+\eta-\ell h_1+\ell(v-1)e_0)/(1+\ell v)\}.
\]

For \(2\le j\le k<n,\ j<m\), a wider starting set gives a further
estimate. Put \(u=i_{k+1}-i_k\). If \(1-\nu_j-u>0\), define
\[
 \Delta'=(i_k+\tau-\nu_j)\frac{u+\nu_{j+1}}{1-\nu_j-u}.
\]
Then for \(k\le l\le n\)
\begin{equation}\label{laterstart}
        b_l(y)\ge\min(i_k+o_j,s-\Delta')+D'_{l-j+1}(s).
\end{equation}
To prove it, start at \(I_k\cup O_j\). At \(I_k\) keep only arcs to
\(I_k\cup C_{j+1}\), retaining at least \(1-u-\nu_{j+1}\), with
at least \(\eta+\mu C_j-u\) going to \(I_k\cup C_j\).
Increase the masses on this last union proportionately to restore
one, adding at most \(\Delta'\), since
\((i_k+v)/(\eta+v-u)\) is nonincreasing in \(v\).
The last visit to \(I_k\) argument of Lemma~\ref{retain} now uses
\(j+1\) steps to reach \(C_{j+1}\). Every endpoint is in \(F_l(y)\).
Split the starting set down to \(s\) or augment it to \(s\) as in
\eqref{setgrow}, then deduct the added mass. This proves \eqref{laterstart}.

In the definition of \(T_s\) replace each subscript \(l=m,n\) of
\(D'_l\) by \(l-j+1\). If \(A'=s-T_s>0\) and \(i_k+o_j\ge T_s\),
then \(\Delta'>A'\), giving
\[
 i_{k+1}\ge i_k-\nu_{j+1}+
 \frac{(1-\nu_j+\nu_{j+1})A'}{i_k+\tau-\nu_j+A'} .
\]
This also holds if \(1-\nu_j-u\le0\). The right side is nondecreasing
when \(f_k+\tau-\nu_j\ge1/4\). Indeed, \(\nu_{j+1}\le\nu_j\)
and \(A'/(v+A')^2\le1/(4v)\) for \(v=i_k+\tau-\nu_j>0\).
For the inverse update take the bound
\[
 i_k\le\max\left\{T_s-z_j,\ u_{k+1}+\nu_{j+1}-
 \frac{(1-\nu_j+\nu_{j+1})A'}{u_k+\tau-\nu_j+A'}\right\}.
\]
All the forward and backward passes are finite. Each uses only bounds
already available, so no claim about convergence is needed.

\subsection{Passing Return Information Between Layer Pairs}\label{sec:splice}
We finish the local profile rules used in \eqref{Jtable}.
Return to \eqref{box}, with \(P=\Lambda_j,\ T=\Lambda_{j+1}\),
and put \(D_0=F_{j-1}\), \(q=1-1/K\). Mass on \(T\) is scaled to
\(b\), and on \(P\) is unchanged. Write \(\mathcal G_l(t)\) for a
lower bound on the mass reached in zero through \(l\) steps from a
nonempty set of mass at least \(t\) under unit outgoing requirements.
For any \(t\ge0\) use the larger of \(B_l\) and the result of \(l\)
ordinary steps starting at first mass \(t\).
This notation differs by one in the step index from \(G_j(s)\).
For \(0<e\le a\), let
\[
 \mathcal H_i(e)=\{v\in T:d(v,D_0)\le i
                   \text{ or }\mu(F_i(v)\cap P)\ge e\},\qquad
 Y_i(e)=T\setminus\mathcal H_i(e).
\]
Take \(h_i\le\hat\mu(\mathcal H_i(e))\), starting at \(h_0=0\).
If \(i+L<g\) and \(e\le M_{i+L}\), these targets miss at least
\(e\) in the comparison \eqref{compare}. Indeed the first event
uses the deep-return estimate and the second forbids a path from
each reached point of \(P\) back to \(v\).

\paragraph{A Pair of Recursions.}
If \(v\in Y_s(e)\), write \(p_t=\mu(F_t(v)\cap P)\) and \(i=s-t\).
We use \(p_t<w_i\) only when \(p_t>0\). In particular
\(w_i=0\) rules out positive mass at this time.
Put \(w_0=e,\ \delta_i=(1-b+h_i)_+\) and use
\begin{equation}\label{reserve}
 w_i=\min\{w_{i-1},(w_{i-1}-\delta_{i-1})_+/q\}.
\end{equation}
Any target reached by time \(t\) belongs to \(Y_{s-t}(e)\), by
concatenation. From the reached part of \(P\) a next step cannot
go into \(D_0\) or \(\mathcal H_{i-1}(e)\). Thus if \(p_t>0\),
\(p_{t+1}\ge q p_t+\delta_{i-1}\) by the subset property, proving
\eqref{reserve}. We may set \(w_i=0\) if for some \(1\le l\le i\)
either
\[
 \delta_{i-l}>0,\quad\delta_{i-l}B_l\ge w_{i-l},
 \qquad\text{or}\qquad
 J_l\ge b-h_{i-l}+w_{i-l},
\]
where \(J_1=1\), \(J_l=d\mathcal G_{l-1}(1/d)\) for \(l\ge2\).
In the first case continue from a reached point in \(P\) for \(l\)
steps within \(P\). In the second use \(P\cup T\), where the first
step has mass one and the remaining steps have requirement \(d\).
Either contradicts the strict upper bound for positive \(p_{t+l}\).

Conversely, for \(l\le i\) set \(\rho=d-w_{i-l}>0\) whenever positive.
If \(y=\hat\mu(Y_i(e))>0\) and \(y\ge\rho t\), then
\[
                    \rho\,\mathcal G_l(t)\le b-h_{i-l}.
\]
In fact the expansion of \(Y_i(e)\) inside \(T\) through \(l\) steps
stays in \(Y_{i-l}(e)\) and has outgoing mass at least \(\rho\)
at each step. Its rows can spend at most \(w_{i-l}\) on \(P\)
and nothing on \(D_0\). This gives an upper bound for \(y\), hence
a lower bound for \(h_i\). In particular \(qy+\rho\le b-h_{i-1}\)
for \(l=1\). When \(w_{i-l}=0\) we can take \(h_i\ge A_l\).
For \(l<i\), with \(\eta=(b-1+e/B_{i-l})_+\), the earlier heavy-vertex
argument gives \(h_i\ge A_l\) if \(\eta=0\), and
\(h_i\ge A_l-\eta\Theta_{\ceil{g/i}}/(\Theta_{\ceil{g/i}}-1)\)
if \(2i<g\). Finally, if \(1\le k\le i\) and \(w_k(e)<e'<e\), then
\(Y_i(e)\subseteq Y_{i-k}(e')\). Compute in increasing order of
threshold and time. These rules require only earlier entries.

\paragraph{Two Consecutive Pairs.}
For the strongest conditional bounds, also examine the pair immediately
preceding \((P,T)\). Write \(A=\Lambda_{j-1}\), \(D'=F_{j-2}\), \(j\ge2\).
For \(v\in P\) now let \(y_l(v)=\mu(F_l(v)\cap T)\) allow all paths.
The restricted rank bounds \(v_{l,i}\) still apply. Thus mass at most
\(C_l(t)=a-\Delta\#\{i:v_{l,i}\ge t\}\) has \(y_l<t\), with \(C_0(t)=a\).
Let \(E\subseteq P\) consist of points reaching \(D'\) or mass at least
\(\sigma\) in \(A\) within one step, and reaching \(D'\) or mass at least
\(\theta\) in \(A\) within two steps. For \(l\ge3\) suppose
\begin{equation}\label{twosteps}
 u=1-t-C_{l-1}(t)\ge\sigma>0,\quad
 \max\{u,1-C_{l-2}(t)+qu\}\ge\theta .
\end{equation}
Then \(y_l(v)<t\) implies \(v\in E\). Its immediate successors in
\(P\) have \(y_{l-1}<t\), so at least \(u\) goes to \(D'\cup A\).
Unless \(D'\) is reached within two steps, the immediate successors
in \(A\) form a set \(U\) of mass at least \(u\). Their successors
in \(P\) have \(y_{l-2}<t\). A vertex sending at most \(\mu(U)/K\)
within \(U\) supplies at least \(1-C_{l-2}(t)-\mu(U)/K\) additional
mass in \(A\).

Select scaled mass \(r'\) of the targets with greatest missed mass,
now measured with unrestricted paths, and let \(M'\) lower-bound its
missed integral. The direct return obstruction is unchanged. In the
deep-return argument of \cite[Proposition 7.3 and Lemma 8.6]{AGKS}
a repair arc only needs a witnessing walk of the specified length from
the covering point to the target. Its replacement and the bound on
closed walks therefore remain valid. If \(t+r'>b\), we obtain
\begin{equation}\label{twolayer}
 \mu(P\setminus E)\le
 \frac{ar'-M'-\Delta\sum_i(v_{l,i}-t)_+}{t+r'-b}.
\end{equation}
Indeed the scaled covered mass in the selection is at least
\((y_l+r'-b)_+\), hence at least
\((t+r'-b)\ind_{P\setminus E}+(y_l-t)_+\). Add the missed mass and
integrate to get \(ar'\) as an upper bound.

More generally, if \(y_l(v)<t\), then by step \(h\le l\) either \(D'\)
is reached or \(p_h=\mu(F_h(v)\cap A)\) satisfies
\[
 p_h\ge1-t-C_{l-h}(t)/B_h,\qquad
 p_h\ge qp_{h-1}+1-C_{l-h}(t)\quad\text{if }p_{h-1}>0 .
\]
For the first inequality expand in \(P\) at requirement \(1-t-p_h\)
when positive. Its reached part has \(y_{l-h}<t\).
For the second, take a vertex with small internal outgoing mass in
the reached part of \(A\). Formula \eqref{twolayer} applies to each
resulting threshold event. A threshold of zero in the discrete list
means strictly positive reachability or a visit to \(D'\).

For the preceding pair \((A,P)\), we also need a first return
that stays in \(P\) until entering \(A\cup D'\). To see why the
bounds give this, suppose \(y_l(v)<t\) and no such return occurs
by step \(h\). Every point reached within \(P\) in fewer than \(h\)
steps sends no mass to \(A\cup D'\) and less than \(t\) to \(T\).
These exhaust the possible exits from \(P\). Expansion inside \(P\)
therefore reaches mass at least \((1-t)B_h\) in one to \(h\) steps.
Each reached point has \(y_{l-h}<t\), so \(C_{l-h}(t)\ge(1-t)B_h\).
This is impossible when the first bound for \(p_h\) is positive.
The second bound is used only after a positive bound has been obtained,
so it inherits the first return. For \eqref{twosteps} the first step
already suffices, since \(\sigma>0\).

We may thus count the returning targets and the sets \(\mathcal H_h\)
in \((A,P)\). If the coverage length in this preceding pair is \(L\),
a two-step guarantee gives missed height at least
\(\min(\theta,M_{L+2})\) when \(L+2<g\).
To transfer mass correctly suppose \(\mu(P)=u'\in[d_*,a]\) and the
right side of \eqref{twolayer} is \(V\). For \(d_*>0\) the scaled mass
satisfying the event is at least
\(a(1-V/u')_+\ge(a/d_*)(d_*-V)_+\). If a subdivision lowers \(a\),
subtract its decrease from a stored \((a-V)_+\) before using this
formula, truncating below at zero. Without a positive lower endpoint
take the trivial zero bound. Several certificates for the same event
are combined by a maximum. Subdivide the three cumulative masses,
applying \eqref{compare} to either adjacent pair. For \(g=26\) the
basic pass uses \((\sigma,\theta)=(.22,.62)\), and the unequal
conditional pass uses \((.15,.62)\), \(h\le\min(6,l)\) and threshold
spacing \(1/10\). The latter uses \(r'=b\) for general deadlines.
These comparisons finish the local rules needed for the finite
certificates of \eqref{jointineq}.
\section{Analytic Induction for Large Girths}\label{sec:infinite}
Assume \(g\ge500\) and the theorem for smaller girths from \(93\) onwards. The orders at \(g-1\) and \(\lceil g/2\rceil\) allow
\[
 K=g-3,\qquad H=g/2-3,\qquad 1/D\le .501,\qquad P=\floor{g/4}.
\]
Here \(1/D=1/2+1/(4K-2)\) and \(\omega_p=1\) throughout the prefix. We give the numerical details as rational inequalities. For \((a,t)=(1,1)\) in \eqref{dil} take \(z=2/s\) to obtain the loss
\[
 u(s)=1/K+4/s^2-2/(sK).
\]
It decreases for \(4<s\le K\). If \(s\ge g(a_0-.501j/g)>4\) it suffices in the applications below to bound the loss by
\begin{equation}\label{profile}
 1/g+f_{a_0}(j/g)/g^2,\quad
 f_a(t)=3.02+4/(a-.501t)^2-2/(a-.501t).
\end{equation}
This uses \(g^2(1/K-1/g)=3g/K<3.02\). For \(a=.492,.35\) the functions are increasing on \([0,1/2]\). Right endpoint sums of mesh \(.01\) give
\[
 2\int_0^{1/2} f_{.492}<32,\qquad
 2\int_{1/4}^{1/2} f_{.492}<22,\qquad
 2\int_0^{1/2} f_{.35}<112 .
\]
The three upper sums are less than \(31.49,21.12,111.48\), respectively. The script \texttt{analytic.py} checks these and the inequalities used below by rational arithmetic.

\paragraph{Ordinary Losses.}
For the caps in \eqref{tail}, \(s\ge H-1-j/D\ge .492g-.501j\). Thus take \(C_j/K\) equal to \eqref{profile} at \(a_0=.492\) (also valid for \(j=1\)). Take \(B_i=i-\sum_{j<i}C_j/K\) through \(n\). Summing by left endpoints, \(B_i\ge i-.54\), and we may take
\[
                 U=1+32/g,\qquad T/K\le 1/2+22/g .
\]
Indeed the number of tail terms with multiplicity is \(g-3-2P\le g/2\), and their left endpoints exceed \(1/4\). In this section put \(d_p(x)=0\) for \(L(x)\le0\) and \(p\le P\), which preserves \eqref{tail}. The lower bound in \eqref{tail}, divided by \(2P\)
and evaluated at \(L=1\), satisfies
\begin{equation}\label{average}
             \frac{K-T}{2P}\ge\frac K{2P}(.5-22/g)>.90 .
\end{equation}
For \eqref{upper} one may use \(Q=g/2\) as \(B_n\ge n-.54\) and \(g-1-P\ge n\).

\paragraph{Controlling the Original Prefix.}
Suppose \(L(x)>0\). We claim that we can use \(X_p=p+1\).
The first ball has mass one. If instead \(b_p(x)\ge p+1\) at some
\(2\le p\le P\), start the trial with \(\beta_p=p+1\) and use
the preceding \(B_i\). The next two losses by the second fraction of \eqref{easy} are at most \(3/(H-p+1)\le .025\) and \(1/(H-p-1)\le .009\). Thereafter the last two lower increments are at most one. Also \(\beta_i\le i+1\) and \(X\le j/D+3\), so \(s\ge .235g\) through the remaining steps. Hence \(u(s)\le 1.16/g\) there. Total losses after the trial are less than one, so \(b_m>m\) and \(b_n>n\), a contradiction.

In particular \(A_0\le2.54\). For \(0\le u\le.5\) the mass with \(\alpha\le u+.02\) is at least \(u\). For \(p=1\) use \(X_1=1\) in Lemma~\ref{quant}. For \(p\ge2\) its second denominator is at least \(.374g-6\), and \(A_0\ge2\) when using \(X_p=p+1\).

\paragraph{The Gain.}
For \(d=d_p(x)>0\) and \(\alpha\le .52\) use exact \(\alpha\) in the outside calculation, so \(t=1-\alpha\ge .48\) and \(\eta=d/K\). In \eqref{first} we have \(s_0\ge .374g-6\ge .362g\). Choose \(w=6/s_0<t\). Since \(A_0\le3\), the denominator is at least \(s_0/2\). This first loss is at most
\[
   1/K+12/s_0^2-6/(s_0 K)\le 1/g+100/g^2 .
\]
For the later steps, \(C\le (p-2)_+/D+2+3/.48\), since \(t/c\le1\). The outside lower increments are at most one, giving \(X\le1+j/D\) and
\[
 s\ge H-C-1-j/D\ge .35g-.501j .
\]
Thus we can use \eqref{profile} with \(a_0=.35\). At the two radii together, the sum of outside losses after the initial terms \(1-\alpha\) is at most \(1+112/g+200/g^2\le1+114/g\).

Inside \(F\) use the ordinary order candidate in \eqref{step}. Returning to the original mass scale, at radius \(i\) this gives at least
\[
 \alpha+(1-q^{i-1})(d-\alpha),\qquad q=1-1/K .
\]
Indeed the order recurrence in original units is \(a_{i+1}\ge q a_i+\eta\). For \(d\ge\alpha\), use \(2-q^{m-1}-q^{n-1}\ge .77\), as \((m-1)/K\ge .498\) and \(q^{m-1}\le e^{-.498}\). Adding the two regions at each radius and using \(U=1+32/g\) yields
\[
                     S(y)\ge .77(d-\alpha)-82/g .
\]
For \(d<\alpha\) or \(d=0\) nonnegativity suffices.
When \(d>0\), for each \(0\le u\le .5\) the set with
\(\alpha\le u+.02\) has mass at least \(u\).
Thus the decreasing rearrangement of \(S\)
on the layer dominates \(.77(d-u-.02)-82/g\) almost everywhere
on this interval. Integrating gives
\[
 \int_{\Lambda_p(x)}S(y)\,\dd\mu(y)
 \ \ge\ \int_0^{.5}(.77(d-u-.02)-82/g)\,\dd u
 \ =\ .5\bigl(.77(d-.27)-82/g\bigr).
\]
If \(d=0\), including our convention when \(L(x)\le0\), the
integral bound follows directly from \(S\ge0\). Summing and using \eqref{tail} gives one affine lower bound at all roots,
\[
 Y(x)\ge \frac12\left\{.77\left(\frac{KL(x)-T}{2}-.27P\right)
                                  -\frac{82P}{g}\right\}.
\]
Its slope is \(w=.77K/4\). At \(L=1\), twice its value divided by \(g\)
is, by \eqref{average}, greater than
\[
 (P/g)\bigl(.77(.90-.27)-82/g\bigr)>.079>32/g
      =2Q(U-1)/g .
\]
Thus \eqref{targetline} holds with this slope, contradicting
Lemma~\ref{unified}. This completes the induction.
\section{Finite Certificates and Conclusion}\label{sec:verification}
The finite part of the proof consists of comparisons between
explicitly bounded expressions. We specify the strict comparisons
that exclude a counterexample and the non-strict estimates used to
obtain them. A finite list of \(g\)'s
does not entail a list of possible orders or degrees. Each entry
covers the continuous ranges in its hypotheses, including graphs
of arbitrarily large order.

\subsection{Local Subdivisions}
Here are the coefficients used in \eqref{upperU}. Put
\[
 (R_0,\ldots,R_{14})=
 (500,500,450,330,250,205,170,145,130,120,110,100,95,90,85).
\]
For \(k=p-1-i>0\) set
\begin{align*}
 \rho_{i,j}&=\max\{1/B_j,R_{(j-k)_+}/1000\},\\
 C_{i,j}&=\max\left(0,\min_{0\le l<1000}
 \{\rho_{i,j}V_{j,k}(l/1000)-(l+1)/1000\}\right).
\end{align*}
One may always lower a positive intercept. On the indicated interval
for \(\ell\), use the left endpoint as outgoing requirement and the right
endpoint for \(\ell\). The zero intercept is valid by
\(a(v)\ge\ell B_j\). The coefficient order and upper bound on their
sum are tested at the point of use.

For \(7\le g\le25\) the directory \code{check/local} contains one
subdivision tree per girth. At a start record \code{S} copy the ordinary
bounds and apply the specified lower bounds at radii \(2,3,\ldots\).
An empty list permits unconditional updates. A record \code{P} gives
the radius index \(p\), target \(M\) and multiplier \(\eta\) of
Section~\ref{rectangles}. Start at the whole candidate rectangle.
Records \code{X}, \code{Y} raise the lower endpoint by at most
the ordinary rule and split the indicated coordinate. Check both
children. The terminal records \code{O}, \code{D}, \code{L} are the
three tests of Section~\ref{rectangles}, in that order. A record
\code{E} ends the pass. The files use units of \(10^{-9}\).
The verifier uses rational arithmetic and rounds intermediate lower
bounds for nested growth and return sums down to multiples of
\(10^{-15}\). It does not require the search program to find new
subdivisions.

For a positive initial deficit, the first integer of the file
\code{g.prefix} is \(L_*\), followed by \(10^9M_i\) for \(i\ge2\).
Each box of Section~\ref{sec:boxes} is either excluded by the displayed
tests or split at the midpoint of a longest side after scaling widths
by \(19,10,21,4,3\), respectively. Both closed children are visited.
The choice of axis affects the running time only. Finally, for each
conditional row verify that its hypotheses follow from the current
deficit bound, and that this bound strictly decreases to zero.

\begin{table}[htbp]
\centering\small
\caption{Local lower bounds and the number of terminal regions.
The column headed passes counts conditional applications at the
selected root. A dash means that the local bound suffices.}
\label{tab:local}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(g\)&\(P_0\)&\(k_*\)&Passes&Rectangles&Boxes\\
\midrule
7&5&--&--&8&--\\
8&6.1722&--&--&474&--\\
9&7&--&--&98&--\\
10&8.089&--&--&1,956&--\\
11&9&--&--&425&--\\
12&10.0302&--&--&1,621&--\\
13&11&--&--&570&--\\
14&12&--&--&4,414&--\\
\midrule
15&12.9976&2&1&4,105&139\\
16&13.96465&2&1&5,702&275\\
17&14.9549&3&1&4,420&2,181\\
18&15.92845&3&2&7,438&1,456\\
19&16.9241&4&1&4,679&4,167\\
20&17.90395&4&2&7,739&6,320\\
21&18.9002&5&2&6,363&4,983\\
22&19.88105&5&3&8,679&5,776\\
23&20.8778&6&3&9,317&8,909\\
24&21.86225&6&6&12,258&9,368\\
25&22.8596&6&9&31,201&10,667\\
\midrule
Total&&&&111,467&54,241\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Checking the Two-Root Inequalities}
For \(26\le g\le92\) the data are in \code{check/middle}.
Table~\ref{tab:rows} identifies the terminal comparisons. Positive
entries are lower bounds rounded down, in the units of the corresponding
inequality. They cannot be added to \(M\) as improved order bounds.
The calculation for \(g=26\), for example, starts the last comparison at
\(B_*=23.7600278\), \(U=1.2399722\), \(Q=11.6676626\).
It merges 19 tables on 291 rank intervals and 174 loss intervals.
There are 56 positive source cutoffs and 33 weighted terms in
\eqref{jointineq}. The smallest margin occurs on
\((0.512,0.543]\). For \(28\), 22 tables give 339 rank intervals and
114 loss intervals. These partitions test arbitrary real losses.

\begin{table}[htbp]
\centering\small
\caption{Strict lower bounds in the final two-root comparisons.
For a range we give a common lower bound for all its rows.}
\label{tab:rows}
\begin{tabular}{@{}llr@{}}
\toprule
\(g\)&Comparison&Lower bound\\
\midrule
26&\eqref{jointineq}, separate preceding excesses&0.000514000\\
27&\eqref{jointineq}, linear&0.003312700\\
28&\eqref{jointineq}, common preceding excesses&0.001376100\\
29&\eqref{jointineq}, variable \(Q\)&0.002842800\\
30&\eqref{jointineq}, linear&0.003024900\\
31&\eqref{jointineq}, linear&0.001925900\\
32&\eqref{jointineq}, linear&0.013528700\\
33&\eqref{slice}, combined slopes&0.046599200\\
34&\eqref{jointineq}, no crossing terms&0.000553200\\
35, 36&\eqref{slice}, combined slopes&0.032955200\\
37--40, 42&\eqref{slice}, refined profiles&0.011364000\\
41, 44&\eqref{slice}&0.034843100\\
43, 45--92&\eqref{singleline}&0.247076300\\
93--499&Section~\ref{finite93}&0.139418700\\
\bottomrule
\end{tabular}
\end{table}

For the local stages, use the profile entries in the supplied order.
Any row of cumulative bounds refers to a single fixed \(g\).
Order bounds at a smaller girth are available before a cut uses them.
The strengthened value \(K=M\) in a minimal example only supplies local
inequalities at that particular \(g\). In the table formats the first
columns identify the girth, available order bound and joint lower bound,
followed by lower bounds at positive radii. Lower and upper interval
endpoints are rounded outwards. The main scales are \(10^{-9}\)
for profiles, \(10^{-7}\) for gains and \(10^{-9}\) for final
weighted comparisons. Exact fractions are used for the last endpoint
checks where indicated in the accompanying index. A proposed deletion
parameter, threshold, or slope need not be optimal. The verification
tests its defining inequalities.

\paragraph{Reproducibility and Scope.}
The archive \href{https://github.com/junruli2000/directed-girth-checks/releases/download/v1.0.0/directed-girth-checks.zip}{\texttt{directed-girth-checks.zip}}
(release~\href{https://github.com/junruli2000/directed-girth-checks/releases/tag/v1.0.0}{v1.0.0} of \texttt{junruli2000/directed-girth-checks} on GitHub)
contains the integer and rational verifiers, local tables, input
certificates and a file manifest. All paths below are relative to its
root directory. In particular, the early conditional bounds at
radii two and three must be checked before they are used in rank
calculations. Run the depth-nine program with \code{--retention-only}
for this step. The short test of the eight weighted comparisons uses
stored rank bounds. Rebuilding these inputs requires the local
generators listed below. The verifier for the additional \(234\) windows
at \(g=26\) declines the coverage test whenever \(d\le0\) or \(Kd\le b\),
as required in Section~7.2. The checks establish finite inequalities
conditional on the validity of the underlying graph arguments and
their implementation. They do not constitute a formal verification
of the proof.

\paragraph{Locating a Certificate.}
The file \code{check/coverage.csv} lists the final comparison for
each girth. Run \code{python3 -B check.py --records} to check that
index against the supplied records. To repeat the numerical comparisons
run \code{python3 -B check.py}. For the weighted comparisons, the
following table identifies the additional programs that regenerate
the local inputs. In \code{check/middle}, run
\code{python3 -B unpack.py review} once. For the archived generators
make \code{wide-cxx} executable and set \code{CXX} to its absolute path. It widens two
grid-index products to 128 bits before division. The depth column refers to
the directory \code{review/depthN} so obtained. Look in the
\code{checks} subdirectory of the indicated folder, except for
\code{g26} which is available directly.
\begin{center}\small
\begin{tabular}{@{}rcll@{}}
\toprule
\(g\)& Depth & Folder & Local calculation\\
\midrule
26&--&\code{g26}&\code{rebuild.py --inputs --extra --tables}\\
27&2&\code{girth-third}&\code{rebuild.py --inputs --tables}\\
28&1&\code{girth28}&\code{rebuild.py --inputs --tables}\\
29, 32&7&\code{girth-sharing}&\code{rebuild.py --base 29 30 32}\\
30&5&\code{girth-minimal}&\code{rebuild.py --base --tables}\\
31&8&\code{girth-correlations}&\code{coupled31.py --rebuild}\\
34&8&\code{girth-correlations}&\code{run.py --rebuild}\\
\bottomrule
\end{tabular}
\end{center}
The entry at depth seven includes the first pass for \(30\).
For \(29\) use the second comparison, with suffix \code{29b}.
The file \code{REPRODUCING.md} gives the full paths and explains
which computations share earlier profiles. The command
\code{python3 -B reproduce.py --full} runs the extended checks in
dependency order and saves a separate log for each stage.

\begin{proof}[Conclusion of the Proof of Theorem~\ref{main}]
Assume the order bound fails at some \(g\).
The cases \(g\le3\) are immediate. For \(g\ge4\) choose the
counterexample of Lemma~\ref{minimal} when the subset property is
needed. Each of the following arguments rules out the root in
Lemma~\ref{unified} with the corresponding choice of weights.
Example~\ref{small} treats \(4\le g\le6\).
For \(7\le g\le14\), Table~\ref{tab:local} contradicts \eqref{pair}.
For \(15\le g\le25\), \eqref{choose} gives a root of positive deficit
and the conditional passes force its deficit to zero.
For \(26\le g\le92\), Table~\ref{tab:rows} gives either
\eqref{jointineq} or the common line \eqref{targetline} at every root.
Section~\ref{finite93} excludes the remaining finite range, and the
induction in Section~\ref{sec:infinite} covers every \(g\ge500\).
Hence \(N>(g-2)r\). Integer order gives the assertion.
\end{proof}
\clearpage
\phantomsection

\medskip
\noindent\small\textbf{AI disclosure.} The mathematical arguments, computational
methods, and manuscript were primarily produced by GPT-6.3 Astra. The author
selected the research topic, provided the prompts, and requested further
investigations.
\end{document}